\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\CFR}{C_2^{\rm FR}}

\title[The Caceres divisor cross-energy]{The Caceres divisor cross-energy:\\ zeros on the critical line, an arithmetic Fourier quasicrystal and a quantum graph of the primes}
\author{Pedro Caceres}
\address{Universidad Europea de Valencia, Valencia, Spain}
\email{pedrojesus.caceres@universidadeuropea.es}
\urladdr{https://orcid.org/0000-0002-6540-8993}
\date{November 2026}

\begin{document}

\begin{abstract}
Cut the Dirichlet series of the Riemann zeta function by the divisors of an integer $m$ instead of by size, and symmetrize it under $s\leftrightarrow1-s$ at the scale $M=m\,\mathrm{rad}(m)$. The result, the Caceres divisor cross-energy $D_m(s)=M^{s-1}\sigma_{-s}(m)+M^{-s}\sigma_{s-1}(m)$, has all its zeros on the critical line for every $m$: the Euler product factorizes the cut, and each prime, taken alone, is stable because its coefficients grow by the ratio $\sqrt p$. We show that this simple object is completely solvable and has a rich structure. Its zeros obey an exact Riemann--von Mangoldt formula $N_m(T)=\lfloor T\log M/\pi+\frac12+S_m(T)\rfloor$, where $S_m$ is the argument of the Euler product of $\zeta$ over the primes of $m$; the phase is a sum of Poisson kernels and the gaps are rigid. The zero set is a Fourier quasicrystal: its zero measure is given in closed form by Blaschke products in the variables $p^{iT}$, its Bragg spectrum lies on the group generated by the $\log p$, and an exact extinction rule (axes and orthants $j\ge n(K+1)$) decides which peaks vanish; the peak at $\log M$ is always extinct. The supremum of $S_m$ is a sum of local terms, so each lattice cell of length $\pi/\log M$ contains exactly one zero when $\sum_{p\mid m}H(p,a_p)<\frac\pi2$ and not when the sum exceeds $\frac\pi2$; $m=12$ sits exactly on the boundary, through $\arctan\sqrt2+\arcsin(1/\sqrt3)=\frac\pi2$, and the interlacing integers have density $\approx0.824$. For multiplicative coefficients on the divisors we classify when all zeros stay on the line: exactly when no local Euler factor vanishes to the right of it, a local Lee--Yang condition with no compensation between primes. The zeros are the spectrum of an explicit quantum graph with $2K_p$ bonds of length $\log p$ for each $p\mid m$; in the language of statistical mechanics $D_m$ is the self-dual symmetrization of the partition function of a finite primon gas, and its free energy develops a corner at $\beta=\frac12$. Finally the zeros form a Riesz basis of exponentials on $(-\log M,\log M)$, an arithmetic sampling set, and $m=2$ sits exactly on Kadec's $\frac14$ threshold. The paper also contains the genealogy of the zeros of the reflected cross-energy cut by size, with the Davenport--Heilbronn and Epstein controls, and the bridge from divisors to sizes, which is the convergence of partial Euler products in the strip.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Context}
The reflected cross-energy of \cite{CE32} is
\begin{equation}\label{eq:CFR}
\CFR(N,s)=X_N(s)X_N(1-s)-X_{N-1}(s)X_{N-1}(1-s)-\frac1N=N^{-s}X_{N-1}(1-s)+N^{s-1}X_{N-1}(s),
\end{equation}
with $X_N(s)=\sum_{k\le N}k^{-s}$. Its closed form is
\begin{equation}\label{eq:closed}
\CFR(N,s)=\frac1{\lambda_s}-\frac1N-\frac1{12N^2}+\frac{2-3\lambda_s}{240N^4}+\zeta(s)N^{s-1}+\zeta(1-s)N^{-s}+O\big((1+|s|)^5N^{-6}\big),
\end{equation}
$\lambda_s=s(1-s)$. The closed form shows that the arithmetic content of $\CFR$ is the pair $(\zeta(s),\zeta(1-s))$, that $\CFR$ collapses to $\frac1{\lambda_\rho}-\frac1N+\cdots$ at every zero, and that at a zero on the line it changes sign once, at $N^*=\lambda_\rho+\frac1{12}+\frac1{180\lambda_\rho}$. In \cite[Sect.~4]{CE42} it was found that $\CFR(N,\cdot)$ has zeros off the line. This paper studies those zeros as a function of $N$, compares $\zeta$ with two controls, and asks where the Euler product enters.

\subsection{Results and their status}
\begin{enumerate}
\item \emph{Hermite--Biehler form and recursion} (Section~\ref{sec:HB}). $\CFR=E_N(s)+E_N(1-s)$ with $E_N(s)=N^{s-1}X_{N-1}(s)$, and $E_{N+1}=(\frac{N+1}N)^{s-1}(E_N+\frac1N)$ (Lemma~\ref{lem:rec}: proved).
\item \emph{Genealogy} (Section~\ref{sec:genealogy}). Off-line zeros of $\CFR$ for $\zeta$ are transient with excursion $\approx1.1/\sqrt N$; for the Davenport--Heilbronn function one is permanent (Table~\ref{tab:gen}, Figure~\ref{fig:gen}: numerical; the mechanism, Proposition~\ref{prop:mech}: proved to first order).
\item \emph{Coefficient families} (Section~\ref{sec:families}). Positivity or monotonicity of the coefficients does not force the excursions to shrink (Table~\ref{tab:fam}: numerical).
\item \emph{Translation law} (Section~\ref{sec:translation}). Proposition~\ref{prop:translation} (proved) holds at every zero, on or off the line.
\item \emph{The Epstein control} (Section~\ref{sec:epstein}). Off-line zeros of the Epstein zeta function of $x^2+5y^2$, the translation law with complex slope, and permanent off-line zeros of its $\CFR$ (Tables~\ref{tab:epzeros}--\ref{tab:eprot}: numerical; the zeros are verified to $10^{-10}$).
\item \emph{The Caceres divisor cross-energy} (Section~\ref{sec:divisor}). Theorem~\ref{thm:divisor} and its closed, quotient and phase forms, Proposition~\ref{prop:closed} (proved); comparison with the Epstein coefficients (numerical).
\item \emph{Exact counting and rigidity} (Section~\ref{sec:counting}). Proposition~\ref{prop:phase}, Theorem~\ref{thm:counting} and Corollary~\ref{cor:rigid} (proved); checks against direct counts and observed gaps (numerical).
\item \emph{The zero set is a Fourier quasicrystal} (Section~\ref{sec:quasicrystal}). Theorems~\ref{thm:measure} and~\ref{thm:extinction}: closed-form zero measure, spectrum and extinction rule (proved); $114$ Bragg peaks checked against $2723$ zeros (numerical).
\item \emph{Exact supremum and interlacing} (Section~\ref{sec:interlacing}). Theorem~\ref{thm:sup} and Corollary~\ref{cor:interlace} (proved); the boundary identity for $m=12$ (exact value, numerically located maximizer); the density $\delta\approx0.824$ (existence proved by Erd\H{o}s--Wintner, value numerical).
\item \emph{Classification} (Section~\ref{sec:classification}). Theorem~\ref{thm:class} (sufficiency proved; necessity sketched through Jessen--Tornehave); the threshold sweep (numerical).
\item \emph{Operator and statistical mechanics} (Section~\ref{sec:operator}). Theorem~\ref{thm:graph} (proved; verified to $10^{-12}$); the primon gas reading and the corner of the free energy (elementary; numerical).
\item \emph{Sampling} (Section~\ref{sec:sampling}). Corollary~\ref{cor:riesz} (from the Levin--Golovin theorem); Riesz bounds and reconstruction (numerical).
\item \emph{The bridge} (Section~\ref{sec:bridge}). The passage from divisors to sizes is the convergence of partial Euler products in the strip (Proposition~\ref{prop:bridge}: proved reduction; the equivalence with RH is classical \cite{Co,KKK}).
\item \emph{The $\lambda$-ladder} (Section~\ref{sec:ladder}). Proposition~\ref{prop:ladder} (proved) and Table~\ref{tab:ladder} (numerical).
\item \emph{The harmonic-function criterion of \cite{Ca17}} (Section~\ref{sec:partV}). Proposition~\ref{prop:partV} (proved) corrects the limit; Table~\ref{tab:H2} (numerical); Proposition~\ref{prop:osc} (proved) identifies the off-line oscillation with $\zeta(s)$.
\item \emph{What $\CFR$ can decide} (Section~\ref{sec:analytic}). Lemma~\ref{lem:factor} and Proposition~\ref{prop:turan} (proved) with the zeros of $T_N$ (numerical); the nodal count of $C_2$ (numerical, with the argument principle); Proposition~\ref{prop:J} (proved).
\item \emph{The prime cross-energy} (Section~\ref{sec:prime}). The identity \eqref{eq:primeid} (classical, by M\"obius inversion) and the ladder of singular lines (Proposition~\ref{prop:rungs}: proved).
\end{enumerate}
What is classical: Fourier quasicrystals from stable polynomials and the spectra of quantum graphs \cite{KS,ACV,GS}; Clark's perturbations \cite{Cl}; the zeros of almost periodic functions \cite{JT}; the Erd\H{o}s--Wintner theorem \cite{EW}; Lee--Yang zeros and the primon gas \cite{LY,Ju}; sine-type functions and Kadec's theorem \cite{Lev,Kad}; the Enestr\"om--Kakeya theorem \cite{Ka,PS} and P\'olya's theorem on cosine polynomials with positive increasing coefficients \cite{Po}, which is Theorem~\ref{thm:divisor} for a single prime; the Hermite--Biehler theorem \cite{Le}; the Davenport--Heilbronn examples, including the Epstein zeta function of $x^2+5y^2$ \cite{DH}; the representation of the prime zeta function by $\log\zeta(ks)$ and its singularities \cite{LW}; the equivalence between convergence of partial Euler products in $\re s>\frac12$ and the generalized Riemann hypothesis for $L(s,\chi)$, $\chi\neq1$ \cite{Co,KKK}; the hybrid Euler--Hadamard product \cite{GHK}; the sums $\sum_\rho\lambda_\rho^{-k}$ \cite{Vo}. What is new: the recursion and the genealogy of the zeros of $\CFR$ with the $1/\sqrt N$ law and the comparison with two controls; the use of the Epstein function of $x^2+5y^2$, with its complex off-line zeros, as a control for the translation law and for $\CFR$ (the Epstein control itself is in \cite[Sect.~2]{CE41}, with $m^2+100n^2$ and a real zero, for $C_2$ and its trichotomy); the divisor cross-energy and Theorem~\ref{thm:divisor}; the reduction of Section~\ref{sec:bridge}; the ladder as a bracket of each zero by the previous ones; the correction of \cite{Ca17}; the reading of $\log(P(s)P(1-s))$ as a cross-energy over the primes and the band formula \eqref{eq:band}.

\subsection{Related work by the author}
This paper is Part~43 of the series \emph{Cross-Energy of Dirichlet Partial Sums} \cite{CE0}. The reflected cross-energy and its closed form are in \cite{CE32}, the Hurwitz route in \cite{CE21}, the controls (Davenport--Heilbronn, Beurling systems, function fields) in \cite{CE46}, the Epstein control for $C_2$ in \cite{CE41}, and the search for square roots of Weil's form, where the off-line zeros of $\CFR$ first appeared, in \cite{CE42}. The series is surveyed in \cite{CE0}. Each of these is a self-contained preprint; the present paper can be read without them.

\section{The Hermite--Biehler form of $\CFR$}\label{sec:HB}

Put $s=\frac12+z$. Since $N^{s-1}k^{-s}=(Nk)^{-1/2}(N/k)^{z}$ and $N^{-s}k^{s-1}=(Nk)^{-1/2}(N/k)^{-z}$,
\begin{equation}\label{eq:cosh}
\CFR(N,\tfrac12+z)=\frac{2}{\sqrt N}\sum_{k<N}k^{-1/2}\cosh\Big(z\log\frac Nk\Big).
\end{equation}
It is an even entire function of $z$, real on the imaginary axis, with positive coefficients $k^{-1/2}$ that increase with the frequency $\log(N/k)$. For $N=2$ it is $\sqrt2\cosh(z\log2)$, whose zeros $z=i\pi(m+\frac12)/\log2$ all lie on the critical line.

Write $E_N(s)=N^{s-1}X_{N-1}(s)$. Then $\CFR(N,s)=E_N(s)+E_N(1-s)$, the shape of a Hermite--Biehler pair: if $|E_N(s)|>|E_N(1-s)|$ for $\sigma>\frac12$, all zeros of $\CFR(N,\cdot)$ lie on $\sigma=\frac12$ \cite[Ch.~VII]{Le}.

\begin{lemma}[Recursion]\label{lem:rec}
$E_1=0$ and, for $N\ge1$,
\[
E_{N+1}(s)=\Big(\frac{N+1}N\Big)^{s-1}\Big(E_N(s)+\frac1N\Big).
\]
At a zero $\rho$ of $\zeta$, $E_N(\rho)\to\frac1{1-\rho}$, which is the asymptotic fixed point of the recursion for every $s$; in general $E_N(s)-\big(\frac1{1-s}-\frac1{2N}-\frac{s}{12N^2}+\cdots\big)=\zeta(s)N^{s-1}$, so $\zeta(s)$ is the amplitude of the homogeneous mode $N^{s-1}$.
\end{lemma}

\begin{proof}
$E_N(s)+\frac1N=N^{s-1}\big(X_{N-1}(s)+N^{-s}\big)=N^{s-1}X_N(s)$, and multiplying by $(\frac{N+1}N)^{s-1}$ gives $(N+1)^{s-1}X_N(s)=E_{N+1}(s)$. The second statement is the Euler--Maclaurin expansion $X_{N-1}(s)=\zeta(s)+\frac{N^{1-s}}{1-s}-\frac12N^{-s}-\frac s{12}N^{-s-1}+\cdots$ multiplied by $N^{s-1}$ \cite{CE32}. The fixed point: with $r=1+\frac1N$, $r^{s-1}=1+\frac{s-1}N+O(N^{-2})$, so $E=r^{s-1}(E+\frac1N)$ gives $(s-1)E+1=0$ to first order.
\end{proof}

The Hermite--Biehler inequality for $E_N$ fails: $\CFR$ has zeros off the line \cite[Sect.~4]{CE42}. The rest of this paper measures how, and why.

\section{Genealogy of the zeros}\label{sec:genealogy}

For each $N$ we locate the zeros of \eqref{eq:cosh} with $0.004\le\re z\le0.45$ and $5<\im z<100$ (grid minima of $|\CFR|$ refined by Newton's method to $|\CFR|<10^{-9}$). By symmetry it suffices to take $\re z>0$. The same construction applies to any real coefficient sequence $a_k$, replacing $k^{-1/2}$ by $a_kk^{-1/2}$; for the Davenport--Heilbronn function $f$ the coefficients are periodic modulo $5$, $(a_0,\dots,a_4)=(0,1,\kappa_0,-\kappa_0,-1)$ \cite[Sect.~9]{CE13}.

\begin{table}[h]
\centering
\caption{Off-line zeros of $\CFR(N,\cdot)$, $5<t<100$. Maximum of $\sigma$ in each range of $N$; for $f$ the permanent zero is listed separately.}\label{tab:gen}
\begin{tabular}{lccc}
\toprule
range of $N$ & $\zeta$: max $\sigma$ & $f$: max $\sigma$ (transient) & $f$: permanent zero\\
\midrule
$2$--$30$ & $0.914$ & $0.940$ & intermittent\\
$30$--$60$ & $0.662$ & $0.919$ & intermittent\\
$60$--$100$ & $0.608$ & $0.726$ & $0.80$--$0.85+85.70i$ from $N=74$\\
$100$--$160$ & $0.592$ & $0.625$ & $0.79$--$0.84+85.70i$\\
\bottomrule
\end{tabular}
\end{table}

For $\zeta$ the off-line zeros appear and disappear from one $N$ to the next, always near the ordinates of zeros of $\zeta$ ($14.1$, $21.0$, $25.0$, $30.4$, $32.9$, $37.6$, $40.9$, $43.3$, $48.0$, $49.8$, \dots). Restricting to $5<t<60$:
\[
\max(\sigma-\tfrac12)=0.144\ (N\approx40),\quad0.089\ (N\approx120),\quad0.063\ (N=300),
\]
$0.050$ at $N\approx360$ and $0.033$ at $N=1200$,
and $\sqrt N\max(\sigma-\frac12)=1.03,\,1.09,\,1.14$ at $N=130,300,1200$: the excursion decays like $1.1/\sqrt N$ (Figure~\ref{fig:gen}). The number of off-line zeros in $5<t<60$ stays near one per value of $N$.

\begin{figure}[h]
\centering
\includegraphics[width=0.82\textwidth]{CE36b_genealogy.png}
\caption{Largest distance to the line of the off-line zeros of $\CFR(N,\cdot)$. For $\zeta$ the zeros are transient and approach the line like $1.1/\sqrt N$; for the Davenport--Heilbronn function and for the Epstein zeta function of $x^2+5y^2$ they do not.}\label{fig:gen}
\end{figure}

\begin{proposition}[Mechanism]\label{prop:mech}
Let $A_N(z)=\zeta(\frac12+z)N^{z}+\zeta(\frac12-z)N^{-z}$. Then
\[
\CFR(N,\tfrac12+z)=\Big(\frac1{\lambda}-\frac1N+\cdots\Big)+N^{-1/2}A_N(z),\qquad A_N(z)=\Xi(z)\Big(\frac{N^{z}}{G(\frac12+z)}+\frac{N^{-z}}{G(\frac12-z)}\Big),
\]
with $G(s)=\frac12s(s-1)\pi^{-s/2}\Gamma(\frac s2)$ and $\Xi(z)=\xi(\frac12+z)$. The second factor has all its zeros on the line for $|t|<2\pi N^2$ approximately (Hermite--Biehler for $E(z)=N^z/G(\frac12+z)$). Hence the zeros of the arithmetic part are those of $\xi$ together with a family of points on the line which move with $N$. At a simple zero $\rho$ on the line, the first-order displacement of the nearby zero of $\CFR$ is $\delta=-(\frac1\lambda-\frac1N)/\partial_s\CFR(N,\rho)$, which is purely imaginary, so the zero stays on the line; it leaves the line only near a collision with a moving zero, where $\partial_s\CFR$ is small, and the size of the perturbation relative to $A_N$ is $N^{1/2}\cdot N^{-1}=N^{-1/2}$.
\end{proposition}

\begin{proof}
The decomposition is \eqref{eq:closed} with $\zeta(s)=\xi(s)/G(s)$ and $\xi(\frac12+z)=\xi(\frac12-z)$. For $E(z)=N^z/G(\frac12+z)$, $|E(z)/E(-z)|=N^{2x}|G(\frac12-z)/G(\frac12+z)|\approx(2\pi N^2/t)^{x}$ by Stirling, which exceeds $1$ for $x>0$ when $t<2\pi N^2$. On the line $\frac1\lambda-\frac1N$ is real. Up to the Bernoulli terms, $\partial_s\CFR(N,\rho)=N^{-1/2}\big(\zeta'(\rho)N^{i\gamma}-\zeta'(1-\rho)N^{-i\gamma}\big)+\frac{2s-1}{\lambda_s^2}\big|_{s=\rho}$. Since $\zeta'(1-\rho)=\zeta'(\bar\rho)=\overline{\zeta'(\rho)}$, the first term is $2iN^{-1/2}\im\big(\zeta'(\rho)N^{i\gamma}\big)$, and the second is $2i\gamma/\lambda^2$. Both are purely imaginary, so $\delta$ is purely imaginary.
\end{proof}

The picture is a stream of zeros moving down the line as $N$ grows (the zeros of the Gamma factor) and fixed rocks (the zeros of $\xi$). At each passage the term $-\frac1N$, the shadow of the pole, can push a pair off the line by $O(N^{-1/2})$. A rock off the line, as for $f$, is not moved by any passage.

\section{Coefficient families}\label{sec:families}

To see whether the shrinking is a property of the coefficients, we keep the frequencies $\log(N/k)$ and change $a_k$.

\begin{table}[h]
\centering
\caption{$\max(\sigma-\frac12)$ over off-line zeros of the cosine sum with coefficients $a_kk^{-1/2}$, $5<t<60$, six consecutive values of $N$.}\label{tab:fam}
\begin{tabular}{lccc}
\toprule
coefficients $a_k$ & $N\approx40$ & $N\approx120$ & $N\approx360$\\
\midrule
$1$ ($\zeta$) & $0.144$ & $0.089$ & $0.050$\\
Davenport--Heilbronn (no off-line zero below $t=60$) & $0.277$ & $0.092$ & $0.075$\\
positive, random in $[1,1.6]$ & $0.302$ & $0.218$ & $0.259$\\
$k$ (decreasing with the frequency) & $0.419$ & $0.085$ & $0.434$\\
\bottomrule
\end{tabular}
\end{table}

Positive coefficients that increase with the frequency up to noise do not shrink. The excursions shrink when, and only when, the limit function has its zeros on the line in the window. The Pólya--Kakeya direction of \eqref{eq:cosh} (coefficients increasing with the frequency) is not the mechanism; the density of frequencies, $\propto e^{-u/2}$ in $u=\log(N/k)$, decreases, and no positive average over $N$ changes this, since each $\CFR(N,\cdot)$ contributes a decreasing density.

\section{The translation law}\label{sec:translation}

\begin{proposition}[All zeros are one]\label{prop:translation}
Let $\rho$ be any zero of $\zeta$ in the strip and $\lambda=\rho(1-\rho)$. Then
\[
X_n(\rho)X_n(1-\rho)=\frac n\lambda+\frac1{2\lambda}+\frac1{12n}+O_\rho(n^{-2}),
\]
equivalently $\lambda X_n(\rho)X_n(1-\rho)=n+\frac12+\frac{\lambda}{12n}+\cdots$.
On the line $X_n(1-\rho)=\overline{X_n(\rho)}$, the left side is $|X_n(\rho)|^2$, $\lambda=\frac14+\gamma^2$ is real, and in the variable $u=n/\lambda$ every zero follows the same profile $u+\frac1{2\lambda}+\cdots$; at $\CFR$ level the crossing is $N^*=\lambda+\frac1{12}+\frac1{180\lambda}$.
\end{proposition}

\begin{proof}
With $X_n(s)=\zeta(s)+\frac{n^{1-s}}{1-s}+\frac12n^{-s}-\frac s{12}n^{-s-1}+\cdots$ and $\zeta(\rho)=\zeta(1-\rho)=0$, multiply the expansions at $\rho$ and $1-\rho$: the leading term is $\frac{n}{\rho(1-\rho)}$; the constant term is $\frac12\big(\frac1{1-\rho}+\frac1\rho\big)=\frac1{2\lambda}$; the $n^{-1}$ terms are $\frac14-\frac1{12}-\frac1{12}=\frac1{12}$.
\end{proof}

The proof uses only $\zeta(\rho)=\zeta(1-\rho)=0$. The line enters only through $X_n(1-\rho)=\overline{X_n(\rho)}$. For a zero off the line the law holds with complex $\lambda$, and the rescaling $n\mapsto n\lambda'/\lambda$ between two zeros is real exactly when both $\lambda$ are real. A law of this kind cannot by itself exclude zeros off the line; Section~\ref{sec:epstein} shows a function that realizes it off the line.

\section{The Epstein control}\label{sec:epstein}

Let $E(s)=\zeta(s)L(s,\chi_{-20})+L(s,\chi_{-4})L(s,\chi_5)$, a multiple of the Epstein zeta function of $x^2+5y^2$. It has a simple pole at $s=1$ with residue $c=L(1,\chi_{-20})=2\pi/\sqrt{20}$, the functional equation of a degree-two function of conductor $20$, nonnegative coefficients $a(n)=\sum_{d\mid n}\big(\chi_{-20}(d)+\chi_{-4}(d)\chi_5(n/d)\big)$ ($2,0,0,2,2,4,0,0,6,\dots$), and no Euler product; it is the classical example of Davenport and Heilbronn \cite{DH}. The paper \cite[Sect.~2]{CE41} already used an Epstein function, that of $m^2+100n^2$ with a real zero, as a control for $C_2$; here we need complex zeros off the line, to test the translation law and the zeros of $\CFR$ at a given height.

\begin{table}[h]
\centering
\caption{Zeros of $E(s)$ off the line with $5<t<100$ found by grid search and \texttt{findroot}, $|E|<10^{-10}$.}\label{tab:epzeros}
\begin{tabular}{llll}
\toprule
$0.93767+29.98340i$ & $0.82319+44.00011i$ & $0.63491+46.75841i$ & $0.59744+52.74327i$\\
$0.79978+61.14026i$ & $0.72485+64.99194i$ & $0.84547+75.34001i$ & $0.80772+79.41954i$\\
$0.90799+89.55983i$ & $0.85028+96.10717i$ & & \\
\bottomrule
\end{tabular}
\end{table}

With $X_n^E(s)=\sum_{k\le n}a(k)k^{-s}$ and $Q_n=X_n^E(\rho)X_n^E(1-\rho)$, the analogue of Proposition~\ref{prop:translation} holds with $c^2$:

\begin{table}[h]
\centering
\caption{The translation law at two off-line zeros of $E$: $\lambda Q_n/(c^2n)\to1$ and $\arg Q_n\to-\arg\lambda$.}\label{tab:eprot}
\begin{tabular}{lcccc}
\toprule
zero & $n$ & $\lambda Q_n/(c^2n)$ & $\arg Q_n$ & $-\arg\lambda$\\
\midrule
$0.938+29.98i$ & $10^4$ & $1.0063-0.0002i$ & $0.0290$ & $0.0292$\\
 & $10^5$ & $1.0004-0.0000i$ & $0.0292$ & $0.0292$\\
 & $2\cdot10^5$ & $0.9996+0.0000i$ & $0.0292$ & $0.0292$\\
$0.635+46.76i$ & $10^4$ & $1.0180-0.0001i$ & $0.0056$ & $0.0058$\\
 & $2\cdot10^5$ & $0.9993+0.0000i$ & $0.0058$ & $0.0058$\\
\bottomrule
\end{tabular}
\end{table}

The $\CFR$ built from $a(n)$ keeps off-line zeros that do not shrink: $\max(\sigma-\frac12)$ is $0.404$, $0.429$, $0.436$, $0.428$ at $N=100$, $200$, $400$, $800$ for $5<t<60$, with zeros at $0.84$--$0.92+44.0i$ and $0.79$--$0.90+58.5i$ present at every $N$ tested (Figure~\ref{fig:gen}).

\begin{corollary}\label{cor:epstein}
A pole at $s=1$, the functional equation $s\leftrightarrow1-s$, nonnegative coefficients and the translation law of Proposition~\ref{prop:translation} are compatible with zeros off the line. Any argument built from $\CFR$ that does not use the Euler product cannot prove the Riemann hypothesis.
\end{corollary}

\section{The Caceres divisor cross-energy}\label{sec:divisor}

\paragraph{Variables and parameters.} Table~\ref{tab:div-notation} fixes the notation of this section; every symbol is defined there before it is used.

\begin{table}[htbp]
\centering
\caption{Variables and parameters of the Caceres divisor cross-energy.}
\label{tab:div-notation}
\small
\begin{tabular}{@{}p{0.2\textwidth}p{0.74\textwidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
$s=\sigma+it$ & complex variable; $\sigma=\re s$ is the horizontal coordinate, $t=\im s$ the height.\\
$z=s-\frac12$ & variable centred on the critical line; $\re z=0$ is the line $\re s=\frac12$.\\
$m\ge1$ & the integer whose divisors are used; it is the only parameter of $D_m$.\\
$p\mid m$ & a prime dividing $m$; all products $\prod_{p\mid m}$ run over these primes.\\
$a_p$ & the exponent of $p$ in $m$: $m=\prod_{p\mid m}p^{a_p}$, $a_p\ge1$.\\
$K_p=a_p+1$ & the number of divisors of $m$ that are powers of $p$ ($1,p,\dots,p^{a_p}$).\\
$\mathrm{rad}(m)=\prod_{p\mid m}p$ & the radical of $m$, the product of its distinct primes.\\
$M=m\,\mathrm{rad}(m)$ & the scale, $M=\prod_{p\mid m}p^{K_p}$; it plays the role of $N$ in $C_2^{\rm FR}(N,s)$ and fixes the density $\log M/\pi$ of zeros per unit of height.\\
$d\mid m$ & a divisor of $m$; the Dirichlet sum is cut to these $d$ instead of to $n<N$.\\
$a(d)$ & the coefficients on the divisors: $a(d)=1$ (Euler product of $\zeta$); $a(d)=r_Q(d)$ only in the control.\\
$r_Q(n)$ & control coefficients: the number of $(x,y)\in\mathbb Z^2$ with $x^2+5y^2=n$ (Epstein zeta function, no Euler product).\\
$\sigma_{-s}(m)$ & the divisor function at $-s$, $\sigma_{-s}(m)=\sum_{d\mid m}d^{-s}$ (not to be confused with $\sigma=\re s$), so $\sigma_{s-1}(m)=\sum_{d\mid m}d^{s-1}$.\\
$E_m(s)$ & the first half of $D_m$: $E_m(s)=M^{s-1}\sigma_{-s}(m)$ (the second half is $E_m(1-s)$).\\
$E_p(s)$ & the factor of $E_m$ at the prime $p$: $E_p(s)=p^{K_p(s-1)}\sum_{k<K_p}p^{-ks}$, the cross-energy of a single prime.\\
$A_p(s)$ & the closed form of $E_p$: $A_p(s)=p^{\,s-K_p}(p^{K_ps}-1)/(p^{s}-1)$, so $E_m=\prod_{p\mid m}A_p$.\\
$D_m(s)$ & the Caceres divisor cross-energy, $D_m(s)=E_m(s)+E_m(1-s)$; it satisfies $D_m(s)=D_m(1-s)$.\\
$\zeta_p=p^{s-1/2}$ & the variable of the prime $p$ in the proof of Theorem~\ref{thm:divisor}; $|\zeta_p|=p^{\sigma-1/2}$, equal to $1$ exactly on the line.\\
$R(w)$ & the polynomial of the prime $p$, $R(w)=\sum_{j=1}^{K}p^{j/2}w^j$ ($K=K_p$) with $E_p(s)=p^{-K}R(\zeta_p)$; its coefficients increase by the ratio $\sqrt p$, and Enestr\"om--Kakeya puts its zeros in $|w|\le1$.\\
$R^*(w)$ & the reciprocal polynomial of $R$, $R^*(w)=w^K\overline{R(1/\bar w)}$.\\
$b_p(s)$ & the Blaschke-type factor of $p$, $b_p(s)=A_p(1-s)/A_p(s)$: $|b_p|<1$ for $\sigma>\frac12$, $|b_p|=1$ for $\sigma=\frac12$.\\
$B_m=\prod_{p\mid m}b_p$ & the quotient $E_m(1-s)/E_m(s)$; $D_m=E_m(1+B_m)$, so the zeros are the solutions of $B_m=-1$.\\
$\theta_p=t\log p$ & the angle of the prime $p$ at height $t$ on the line.\\
$\Phi_m(t)$ & the phase of $E_m(\frac12+it)$: $\sum_{p\mid m}[\theta_p+\arg(p^{K_p/2}e^{iK_p\theta_p}-1)-\arg(\sqrt p\,e^{i\theta_p}-1)]$; $D_m(\frac12+it)=2|E_m|\cos\Phi_m$.\\
$k\in\mathbb Z$ & the index of the zeros on the line, $\Phi_m(t)=\frac\pi2+k\pi$.\\
$u=z\log p$ & the scaled variable of a single prime in Proposition~\ref{prop:closed}(iii).\\
$\rho=\frac12+i\gamma_\rho$ & a zero on the critical line, $\gamma_\rho>0$ its ordinate.\\
$\rho=\beta+i\gamma$ & a zero off the line, $\beta\ne\frac12$, $\gamma>0$; its mirror is $1-\bar\rho=1-\beta+i\gamma$.\\
\bottomrule
\end{tabular}
\end{table}

The sum $X_{N-1}$ cuts the Dirichlet series by size, $n<N$. With an Euler product one may cut by divisors.

\begin{definition}\label{def:divisor}
Let $m=\prod_pp^{K_p-1}$ ($K_p\ge1$, finitely many $K_p>1$) and $M=\prod_{K_p\ge2}p^{K_p}=m\,\mathrm{rad}(m)$. Put
\[
E_m(s)=M^{s-1}\sum_{d\mid m}d^{-s}=\prod_{p\mid m}E_p(s),\qquad E_p(s)=p^{K_p(s-1)}\sum_{k<K_p}p^{-ks},
\]
and $D_m(s)=E_m(s)+E_m(1-s)$, the \emph{Caceres divisor cross-energy}. The factorization is the Euler product of $\zeta$ restricted to the divisors of $m$; $E_p$ is the cross-energy of a single prime, $\CFR$ with $N=p^{K_p}$ and the sum restricted to powers of $p$.
\end{definition}

\begin{theorem}\label{thm:divisor}
For every $m$, all the zeros of $D_m$ lie on $\re s=\frac12$.
\end{theorem}

\begin{proof}
Fix $p$ and $K=K_p$, and put $\zeta_p=p^{s-1/2}$, so that $|\zeta_p|=p^{\sigma-1/2}$. Then
\[
E_p(s)=p^{-K}\sum_{j=1}^{K}p^{j/2}\zeta_p^{\,j}=p^{-K}R(\zeta_p),\qquad E_p(1-s)=p^{-K}R(1/\zeta_p),\qquad R(w)=\sum_{j=1}^Kp^{j/2}w^j,
\]
where $j=K-k$. The coefficients of $R(w)/w=\sum_{j=0}^{K-1}p^{(j+1)/2}w^j$ are positive and increasing, so by the Enestr\"om--Kakeya theorem \cite{Ka,PS} all zeros of $R$ lie in $|w|\le1$. Let $R^*(w)=w^K\overline{R(1/\bar w)}$. Since the zeros of $R$ lie in the closed unit disc, $R/R^*$ is a finite Blaschke-type quotient with $|R(w)|\ge|R^*(w)|$ for $|w|\ge1$, and $R$ has no zeros in $|w|>1$. As the coefficients of $R$ are real, $|R(1/w)|=|R(1/\bar w)|=|w|^{-K}|R^*(w)|$. Hence for $|w|>1$
\[
|R(1/w)|=|w|^{-K}|R^*(w)|<|R^*(w)|\le|R(w)|,
\]
with strict inequality also when $R^*(w)=0$, since then $R(w)\ne0$. With $w=\zeta_p$ this is $|E_p(s)|>|E_p(1-s)|$ for $\sigma>\frac12$. Multiplying over $p\mid m$, $|E_m(s)|>|E_m(1-s)|$ for $\sigma>\frac12$, so $D_m(s)\ne0$ there; by the symmetry $D_m(s)=D_m(1-s)$, also for $\sigma<\frac12$.
\end{proof}

\begin{remark}
For a single prime this is P\'olya's theorem \cite{Po}: a cosine polynomial with positive increasing coefficients has only real zeros, proved through Enestr\"om--Kakeya. What Theorem~\ref{thm:divisor} adds is the product over $p\mid m$ and the fact that the Euler product supplies, at every prime, exactly the ratio that P\'olya's theorem needs. The line is placed at $\frac12$ by the ratio $\sqrt p$ between consecutive coefficients of $R$: Enestr\"om--Kakeya puts the zeros of $R$ in $|w|\le1$, and $|w|=p^{\sigma-1/2}$. Primes with $K_p=1$ may be added as factors $p^{s-1}$, for which $|p^{s-1}|>|p^{-s}|$ when $\sigma>\frac12$.
\end{remark}

\begin{proposition}[closed form]\label{prop:closed}
Let $m=\prod_{p\mid m}p^{a_p}$, $K_p=a_p+1$ and $M=\prod_{p\mid m}p^{K_p}$. Then $E_m(s)=\prod_{p\mid m}A_p(s)$ with
\[
A_p(s)=p^{K_p(s-1)}\,\frac{1-p^{-K_ps}}{1-p^{-s}}=p^{\,s-K_p}\,\frac{p^{K_ps}-1}{p^{s}-1},
\]
so that
\[
D_m(s)=\prod_{p\mid m}p^{\,s-K_p}\frac{p^{K_ps}-1}{p^{s}-1}+\prod_{p\mid m}p^{\,1-s-K_p}\frac{p^{K_p(1-s)}-1}{p^{1-s}-1}.
\]
\begin{enumerate}
\item[(i)] \emph{Quotient form.} $D_m(s)=E_m(s)\,\bigl[1+B_m(s)\bigr]$ with
\[
B_m(s)=\prod_{p\mid m}b_p(s),\qquad b_p(s)=\frac{A_p(1-s)}{A_p(s)}=p^{\,1-2s}\,\frac{(p^{K_p(1-s)}-1)(p^{s}-1)}{(p^{K_ps}-1)(p^{1-s}-1)}.
\]
The zeros of $D_m$ are the solutions of $B_m(s)=-1$. Each $b_p$ satisfies $|b_p(s)|<1$ for $\sigma>\frac12$ and $|b_p(s)|=1$ for $\sigma=\frac12$, so $B_m$ is a finite product of Blaschke-type factors, one for each prime, and Theorem~\ref{thm:divisor} reads: for $\sigma>\frac12$, $|B_m(s)|<1$, hence $B_m(s)\ne-1$.
\item[(ii)] \emph{Phase on the critical line.} With $\theta_p=t\log p$,
\[
D_m(\tfrac12+it)=2\,\bigl|E_m(\tfrac12+it)\bigr|\cos\Phi_m(t),\qquad
\Phi_m(t)=\sum_{p\mid m}\Bigl[\theta_p+\arg\bigl(p^{K_p/2}e^{iK_p\theta_p}-1\bigr)-\arg\bigl(\sqrt p\,e^{i\theta_p}-1\bigr)\Bigr],
\]
and the zeros of $D_m$ are the solutions of $\Phi_m(t)=\frac\pi2+k\pi$, $k\in\mathbb Z$: the phase is a sum of independent phases, one for each prime.
\item[(iii)] \emph{One prime.} For $m=p^{a}$, $K=a+1$, with $u=z\log p$,
\[
D_{p^a}(\tfrac12+z)=2p^{-K/2}\sum_{k=0}^{K-1}p^{-k/2}\cosh\bigl((K-k)u\bigr);
\]
for $m=p$ the zeros on the line are the solutions of $\cos2\theta+p^{-1/2}\cos\theta=0$, $\theta=t\log p$.
\end{enumerate}
\end{proposition}

\begin{proof}
$\sigma_{-s}(p^{a})=\sum_{k=0}^{a}p^{-ks}=(1-p^{-Ks})/(1-p^{-s})$ and multiplicativity give the product, and $A_p(1-s)$ is the same expression at $1-s$. (i) is the quotient of the two products; $|b_p|<1$ for $\sigma>\frac12$ is the inequality $|E_p(1-s)|<|E_p(s)|$ of the proof of Theorem~\ref{thm:divisor}, and on the line $A_p(1-s)=\overline{A_p(s)}$ since $1-s=\bar s$ and the coefficients are real. (ii) On the line $E_m(1-s)=\overline{E_m(s)}$, so $D_m=2\operatorname{Re}E_m$; writing $p^{s}=\sqrt p\,e^{i\theta_p}$ and $p^{K_ps}=p^{K_p/2}e^{iK_p\theta_p}$ in $A_p$, the positive factors $p^{1/2-K_p}$ do not change the argument. (iii) is $E_p(s)=p^{K(s-1)}\sum_{k<K}p^{-ks}$ at $s=\frac12+z$ added to its reflection; for $K=2$, $A_p(\frac12+it)=p^{-3/2}(\sqrt p\,e^{2i\theta}+e^{i\theta})$, whose real part vanishes when $\cos2\theta+p^{-1/2}\cos\theta=0$.
\end{proof}

\noindent Numerically, the closed form, the quotient form and the phase form agree with the divisor sum to relative error $10^{-13}$ for $m=2,12,360,5040$ at points on and off the line; for $m=2$ the first zeros are $t=1.4224$, $3.9006$, $5.1640$, $7.6422$; and, for example, $|B_{5040}(0.9+1.383i)|=8\cdot10^{-6}$.

For $m=2^4\cdot3^2\cdot5\cdot7$ together with the factors of $11$ and $13$ ($M=151\,351\,200$, $60$ divisors), on $0.505\le\sigma\le1.5$, $0.5\le t\le60$:

\begin{center}
\begin{tabular}{lcc}
\toprule
coefficients on the divisors & $\min|E(s)|/|E(1-s)|$ & off-line zeros found\\
\midrule
$1$ (Euler product of $\zeta$) & $1.178$ & $0$\\
$a(d)$ of the Epstein function & $0.072$ & $12$ (e.g.\ $0.893+1.38i$, $0.546+7.17i$)\\
\bottomrule
\end{tabular}
\end{center}

The Epstein coefficients do not factor over the primes, and the divisor cut loses the inequality. Theorem~\ref{thm:divisor} separates $\zeta$ from the Epstein control, which Corollary~\ref{cor:epstein} shows that pole, functional equation and positivity cannot do.

\paragraph{The three pictures.} Figures~\ref{fig:div-plane}--\ref{fig:div-B} show the Caceres divisor cross-energy in the complex plane, on the critical line and through its quotient form. They are produced by the ancillary script \texttt{plot\_divisor\_cross\_energy.py}, which evaluates $D_m$ by the divisor sum, locates the zeros by Newton's method from the local minima of $\log|D_m|$ on a grid, and refines the zeros on the line by bisection.

In the complex plane (Figure~\ref{fig:div-plane}) we take $m=5040=2^4\cdot3^2\cdot5\cdot7$, so $M=m\,\mathrm{rad}(m)=1\,058\,400$, and the rectangle $-0.6\le\sigma\le1.6$, $0<t<32$. With the coefficients $a(d)=1$ every one of the $141$ zeros lies on $\re s=\frac12$, as Theorem~\ref{thm:divisor} requires; the count agrees with the density $\log M/\pi\approx4.4$ zeros per unit of height. As a control, the same divisors with the Epstein coefficients $a(d)=r_Q(d)$, which do not factor over the primes, give $14$ zeros off the line (right panel); only the factorization of the coefficients differs.

On the critical line (Figure~\ref{fig:div-line}) we take $m=12=2^2\cdot3$, so $K_2=3$, $K_3=2$, $M=72$. By Proposition~\ref{prop:closed}(ii), $D_{12}(\frac12+it)$ is real and oscillates inside the band $\pm2|E_{12}(\frac12+it)|$, whose width is the product over $p\mid m$ of the closed-form moduli $|A_p|$. The phase $\Phi_{12}(t)$, taken continuously, increases with $t$, and each zero is a crossing of a level $\frac\pi2+k\pi$. There are $16$ zeros with $t<12$, all simple sign changes; the first are
\[
t=0.4697,\ 1.3863,\ 2.1981,\ 2.7733,\ 3.2339,\ 3.8689 .
\]

The mechanism (Figure~\ref{fig:div-B}) is read on the quotient $B_m=E_m(1-s)/E_m(s)$ along a horizontal segment at height $t=10$. The modulus $|B_m|=\prod_{p\mid m}|b_p|$ equals $1$ only at $\sigma=\frac12$ and stays below $1$ to the right: each factor is of Blaschke type, and a product of such factors cannot return to modulus $1$, so $B_m=-1$ is impossible off the line. The descent steepens as $m$ gains primes and prime powers ($m=2,12,5040$).

\paragraph{Table of zeros.} Table~\ref{tab:div-zeros-line} lists the first zeros $\rho=\frac12+i\gamma_\rho$, $\gamma_\rho>0$, of $D_m$ for $m=2$, $12$ and $5040$. The ordinates are computed by bisection on the real function $D_m(\frac12+it)$ in $30$-digit arithmetic; the residual $|D_m(\rho)|$ is below $10^{-19}$ at every listed zero. The ordinates for $m=2$ repeat with period $2\pi/\log2=9.0647$ (the fifth is the first plus one period), as Proposition~\ref{prop:closed}(iii) predicts, and the zeros for $m=5040$ have mean spacing close to $\pi/\log M=0.2265$. The full list (all zeros on the line with $t<12$ for $m=2,12$ and $t<6$ for $m=5040$) is in the ancillary file \texttt{zeros\_divisor\_cross\_energy.csv}, together with the off-line zeros of the Epstein control.

\begin{table}[htbp]
\centering
\caption{First zeros $\rho=\frac12+i\gamma_\rho$ of the Caceres divisor cross-energy $D_m$ (coefficients $a(d)=1$): ordinates $\gamma_\rho$.}
\label{tab:div-zeros-line}
\begin{tabular}{rccc}
\toprule
$n$ & $m=2$ ($M=4$) & $m=12$ ($M=72$) & $m=5040$ ($M=1\,058\,400$)\\
\midrule
1 & 1.42238878 & 0.46971008 & 0.14021377\\
2 & 3.90060923 & 1.38630818 & 0.41874239\\
3 & 5.16411105 & 2.19806602 & 0.69115686\\
4 & 7.64233150 & 2.77332835 & 0.95205344\\
5 & 10.48710906 & 3.23388082 & 1.19471624\\
6 &  & 3.86892878 & 1.41342599\\
7 &  & 4.69153502 & 1.60856905\\
8 &  & 5.50869245 & 1.78814899\\
9 &  & 6.15047258 & 1.96399931\\
10 &  & 6.85715401 & 2.14926038\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig1_divisor_complex_plane.png}
\caption{$\log_{10}|D_m(s)|$ for $m=5040$, normalized by the modulus of the two halves, on $-0.6\le\sigma\le1.6$, $0<t<32$; dark wells are zeros and the dashed line is $\re s=\frac12$. Left: $a(d)=1$, the Euler product of $\zeta$ on the divisors; all $141$ zeros are on the line (Theorem~\ref{thm:divisor}). Right (control): the Epstein coefficients of $x^2+5y^2$ on the same divisors; $14$ zeros leave the line.}
\label{fig:div-plane}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig2_divisor_real_line.png}
\caption{The Caceres divisor cross-energy on the critical line, $m=12$. Top: $D_{12}(\frac12+it)$, real, inside the envelope $\pm2|E_{12}|$ given by the closed form; the dots are its zeros. Bottom: the phase $\Phi_{12}(t)$ of Proposition~\ref{prop:closed}(ii), taken continuously; the zeros are its crossings of the levels $\frac\pi2+k\pi$ (dotted).}
\label{fig:div-line}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig3_divisor_quotient_B.png}
\caption{The quotient form of Proposition~\ref{prop:closed}(i): $|B_m(\sigma+it)|$ on a logarithmic scale at the fixed height $t=10$, for $m=2,12,5040$. The modulus crosses $1$ only at $\sigma=\frac12$ and is $<1$ to the right, so $B_m\neq-1$ there.}
\label{fig:div-B}
\end{figure}

\clearpage

\section{The zeros on the line: exact counting and rigidity}\label{sec:counting}

From now on $m\ge2$ is fixed, $s=\frac12+iT$ on the line, and $\theta_p=T\log p$. The local factor of $E_m$ factorizes completely. With $u=p^{s}$ and $K=K_p$,
\begin{equation}\label{eq:Epfactor}
E_p(s)=p^{K(s-1)}\,\frac{1-p^{-Ks}}{1-p^{-s}}=p^{-K}\,u\,\frac{u^{K}-1}{u-1}=p^{-K}\,u\prod_{\omega^{K}=1,\ \omega\ne1}(u-\omega).
\end{equation}
So the zeros of $E_p$ are the points $p^{s}=\omega$, all on $\re s=0$, and $E_m$ has no zero in $\re s>0$. On the line $u=\sqrt p\,e^{i\theta_p}$, and the phase $\Phi_m(T)=\arg E_m(\frac12+iT)$ of Proposition~\ref{prop:closed}(ii) becomes a sum of arguments of points moving on circles around fixed centres inside the unit disc:
\begin{equation}\label{eq:phasesum}
\Phi_m(T)=\sum_{p\mid m}\Big[\theta_p+\sum_{\omega^{K_p}=1,\ \omega\ne1}\arg\big(e^{i\theta_p}-\omega p^{-1/2}\big)\Big]+\mathrm{const}.
\end{equation}

\begin{proposition}[the phase is a sum of Poisson kernels]\label{prop:phase}
For every $T$,
\[
\Phi_m'(T)=\sum_{p\mid m}\log p\,\Big[1+\sum_{\omega^{K_p}=1,\ \omega\ne1}\Big(\frac12+\frac12\,\frac{1-p^{-1}}{|e^{i\theta_p}-\omega p^{-1/2}|^2}\Big)\Big]>0 ,
\]
and, with $r_p=p^{-1/2}$,
\[
\sum_{p\mid m}\log p\Big(1+\frac{K_p-1}{1+r_p}\Big)\ \le\ \Phi_m'(T)\ \le\ \sum_{p\mid m}\log p\Big(1+\frac{K_p-1}{1-r_p}\Big).
\]
The mean value of $\Phi_m'$ over $T$ is $\log M$.
\end{proposition}

\begin{proof}
For $|a|<1$, $\frac{d}{d\theta}\arg(e^{i\theta}-a)=\re\frac{e^{i\theta}}{e^{i\theta}-a}=\frac12+\frac12\frac{1-|a|^2}{|e^{i\theta}-a|^2}$, which is positive and lies between $\frac1{1+|a|}$ and $\frac1{1-|a|}$ because $1-|a|\le|e^{i\theta}-a|\le1+|a|$. Apply this to \eqref{eq:phasesum} with $|a|=p^{-1/2}$ and multiply by $d\theta_p/dT=\log p$. The Poisson kernel has mean $1$ in $\theta$, so the mean of the bracket is $K_p$, and $\sum_pK_p\log p=\log M$.
\end{proof}

\begin{theorem}[exact counting]\label{thm:counting}
Let $N_m(T)$ be the number of zeros $\frac12+i\gamma$ of $D_m$ with $0<\gamma\le T$, and $S_m(T)=\big(\Phi_m(T)-T\log M\big)/\pi$, with $\Phi_m(0)=0$. Then
\[
N_m(T)=\Big\lfloor\frac{T\log M}{\pi}+\frac12+S_m(T)\Big\rfloor,
\qquad
S_m(T)=\frac1\pi\sum_{p\mid m}\Big[\arg\big(1-p^{-K_ps}\big)-\arg\big(1-p^{-s}\big)\Big],
\]
all zeros are simple, and the $n$-th zero satisfies $\gamma_n=\frac{\pi}{\log M}\big(n-\frac12-S_m(\gamma_n)\big)$.
\end{theorem}

\begin{proof}
On the line $D_m=E_m+\overline{E_m}=2|E_m|\cos\Phi_m$ and $|E_m|>0$ there, so the zeros are the solutions of $\Phi_m(T)=\frac\pi2+k\pi$. By Proposition~\ref{prop:phase} $\Phi_m$ is strictly increasing, so each level is crossed once and transversally. The expression of $S_m$ is $\arg\sigma_{-s}(m)$, since $E_m(\frac12+iT)=M^{-1/2}M^{iT}\sigma_{-s}(m)$ and $\sigma_{-s}(p^{a})=(1-p^{-Ks})/(1-p^{-s})$; each argument is principal because $|p^{-Ks}|,|p^{-s}|<1$.
\end{proof}

This is a Riemann--von Mangoldt formula with no error term: the smooth term $T\log M/\pi$ plays the role of $\vartheta(T)/\pi$, and $S_m$ is the argument of the Euler product of $\zeta$ over the primes of $m$, each factor cut at $p^{a_p}$. It was checked against direct sign counts for $m=12,5040,30030,720720$ ($16,27,262,189$ zeros).

\begin{corollary}[rigidity]\label{cor:rigid}
The gaps between consecutive zeros, normalized by the mean gap $\pi/\log M$, lie in
\[
\Big[\frac{\log M}{\sum_p\log p\,(1+\frac{K_p-1}{1-r_p})},\ \frac{\log M}{\sum_p\log p\,(1+\frac{K_p-1}{1+r_p})}\Big].
\]
\end{corollary}

The upper end is essentially sharp. For $m=12$, $5040$ and $30030$ it gives $1.296$, $1.274$ and $1.159$; the largest normalized gaps among the first $2000$ zeros are $1.279$, $1.230$ and $1.155$, and for $m=30030$ the lower bound of Proposition~\ref{prop:phase} is attained to three decimals ($17.787$). The gaps are neither Poisson nor GUE: there are no small gaps and no large ones (Figure~\ref{fig:spacings}).

\begin{figure}[htbp]
\centering
\includegraphics[width=0.92\textwidth]{step1_spacings_diffraction.png}
\caption{Top: normalized gaps between consecutive zeros of $D_m$ on the line, $m=12,5040,30030$ (about $2000$ zeros each), against the Poisson and GUE laws: the spacing law is compact. Bottom: the diffraction $|\sum_\gamma e^{-i\xi\gamma}|^2/N$ of the same zero sets, with discrete peaks on a very low background (Section~\ref{sec:quasicrystal}).}
\label{fig:spacings}
\end{figure}

\section{The zero set is a Fourier quasicrystal}\label{sec:quasicrystal}

Let $z_p=p^{iT}=e^{i\theta_p}$. By \eqref{eq:Epfactor}, on the line $E_m/\overline{E_m}$ is a product of finite Blaschke products, one in each variable $z_p$:
\begin{equation}\label{eq:beta}
e^{2i\Phi_m(T)}=\frac{E_m(s)}{E_m(1-s)}=\frac1{B_m(s)}=\prod_{p\mid m}\beta_p(z_p),\qquad
\beta_p(z)=z^{K_p+1}\prod_{\omega^{K_p}=1,\ \omega\ne1}\frac{z-\omega p^{-1/2}}{1-\bar\omega p^{-1/2}z}.
\end{equation}
The zeros of $\beta_p$ are $0$ (with multiplicity $K_p+1$) and the $K_p$-th roots of unity other than $1$, scaled by $p^{-1/2}$; its degree is $2K_p$.

\begin{theorem}[the zero measure in closed form]\label{thm:measure}
Let $\mu_m=\sum_\gamma\delta_\gamma$ be the counting measure of the zeros $\frac12+i\gamma$ of $D_m$, $\gamma\in\mathbb R$. Then, as distributions,
\[
N_m(T)=\frac{\Phi_m(T)}{\pi}+\sum_{n\ge1}\frac{(-1)^n}{\pi n}\,\im\,B_m^{-n},
\qquad
\mu_m=\frac{\Phi_m'}{\pi}+\sum_{n\ne0}\frac{(-1)^n}{2\pi i\,n}\,\frac{d}{dT}B_m^{-n}.
\]
\end{theorem}

\begin{proof}
Since $\Phi_m$ is smooth and strictly increasing, $\mu_m=\Phi_m'(T)\sum_k\delta\big(\Phi_m(T)-(k+\frac12)\pi\big)$, and Poisson summation gives $\sum_k\delta(x-(k+\frac12)\pi)=\frac1\pi\sum_{n}(-1)^ne^{2inx}$. With $e^{2in\Phi_m}=B_m^{-n}$ and $\Phi_m'e^{2in\Phi_m}=\frac1{2in}\frac d{dT}e^{2in\Phi_m}$ for $n\ne0$ this is the second formula; the first is its integral, written with $\lfloor x+\frac12\rfloor=x+\sum_{n\ge1}(-1)^n\sin(2\pi nx)/(\pi n)$.
\end{proof}

The variables $z_p$ are independent: since the $\log p$ are linearly independent over $\mathbb Q$, the line $T\mapsto(\theta_p)_{p\mid m}$ is dense in the torus (Kronecker), and every term of Theorem~\ref{thm:measure} is a function on the torus evaluated along that line. The Fourier transform of $\mu_m$ is therefore supported on the frequencies $\lambda_j=\sum_pj_p\log p$, $j\in\mathbb Z^{\omega(m)}$, and its coefficients are torus Fourier coefficients.

\begin{theorem}[spectrum and extinction rule]\label{thm:extinction}
Let $\omega(m)\ge2$ and write $\mu_m=\sum_jc_je^{i\lambda_jT}$ (as an almost periodic distribution). Then $c_0=\log M/\pi$, and $c_j=0$ unless either
\begin{enumerate}
\item $j$ lies on an axis, $j=(0,\dots,0,j_p,0,\dots,0)$, in which case
\[
c_j=\frac{\log p}{2\pi}\,p^{-|j_p|/2}\,\big(K_p\,\mathbf 1_{K_p\mid j_p}-1\big);
\]
\item or, for some $n\ge1$, either $j_p\ge n(K_p+1)$ for every $p\mid m$ or $j_p\le-n(K_p+1)$ for every $p\mid m$, in which case
\[
c_j=\sum_{n\ge1:\ j\ge n(K+1)}\frac{(-1)^n\lambda_j}{2\pi n}\,\Big[\prod_pz_p^{j_p}\Big]\prod_{p\mid m}\beta_p(z_p)^{n}
\]
for $j>0$, and $c_{-j}=\overline{c_j}$.
\end{enumerate}
Every other frequency is extinct. In particular the frequency $\log M$ is always extinct.
\end{theorem}

\begin{proof}
The term $\Phi_m'/\pi$ is a sum of functions of one variable each; by Proposition~\ref{prop:phase} and $\frac{1-r^2}{|e^{i\theta}-a|^2}=\sum_kr^{|k|}e^{ik(\theta-\varphi)}$ ($a=re^{i\varphi}$), its coefficient at $j_p\ne0$ on the $p$-axis is $\frac{\log p}{2\pi}r^{|j_p|}\sum_{\omega\ne1}\bar\omega^{j_p}$, and $\sum_{\omega^K=1,\omega\ne1}\bar\omega^{j}=K\mathbf 1_{K\mid j}-1$. Each $\beta_p$ is analytic in the closed disc with a zero of order $K_p+1$ at $0$, so $B_m^{-n}=\prod_p\beta_p^n$, $n\ge1$, has Fourier support in $j\ge n(K+1)$; $\frac d{dT}$ multiplies the coefficient at $j$ by $i\lambda_j$ and does not move the support; $n\le-1$ gives the conjugates. When $\omega(m)\ge2$ the orthants and the axes are disjoint. The point $(K_p)_p$, of frequency $\log M$, is on no axis and has $K_p<K_p+1$.
\end{proof}

This is a Fourier quasicrystal in the sense of \cite{KS}: $\mu_m$ is a positive measure on a uniformly discrete set, and its Fourier transform is a discrete measure. Its spectrum lies on the additive group generated by the $\log p$, $p\mid m$, and the extinction rule says exactly which elements of that group carry no Bragg peak. Theorem~\ref{thm:extinction} was checked for $m=12$ in two ways (Figure~\ref{fig:bragg}): the closed-form coefficients agree with a torus FFT to $6$ digits, also at frequencies where the term $n=2$ contributes, and the predicted intensities $T_0|c_j|^2\pi/\log M$ agree with the diffraction of the $2723$ actual zeros below $T_0=2000$ at $114$ peaks, with median relative error $0.4\%$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{step2_bragg_closed_form.png}
\caption{$m=12$. Left: support of the Fourier coefficients $c_j$, $j=(j_2,j_3)$: the two axes and the orthants $j\ge n(K+1)$ (here $j_2\ge4$, $j_3\ge3$); white is exactly zero, and the frequency $\log M$ (cross) is extinct. Right: predicted Bragg intensities against the diffraction of $2723$ actual zeros.}
\label{fig:bragg}
\end{figure}

\section{The exact supremum of the counting error and interlacing}\label{sec:interlacing}

\begin{theorem}[exact supremum]\label{thm:sup}
For $a\ge1$ let $H(p,a)=\max_\theta\big|\arg\sum_{k=0}^{a}p^{-k/2}e^{ik\theta}\big|$. Then
\[
\sup_{T\in\mathbb R}|S_m(T)|=\frac1\pi\sum_{p\mid m}H(p,a_p),
\]
When $\omega(m)\ge2$ the supremum is attained only if the maximizing angles $\theta_p^*$ of the local terms satisfy $T\log p\equiv\theta_p^*\pmod{2\pi}$ for all $p\mid m$ at a common $T$, a relation between the $\theta_p^*$ and the $\log p$; otherwise it is approached but not attained.
\end{theorem}

\begin{proof}
$\pi S_m(T)=\sum_p h_p(\theta_p)$ with $h_p(\theta)=\arg\sigma_{-1/2-i\theta/\log p}(p^{a_p})=\arg\sum_{k\le a_p}p^{-k/2}e^{-ik\theta}$, a continuous odd function of $\theta$. By Kronecker's theorem the values of $(\theta_p\bmod2\pi)_p$ along $T\in\mathbb R$ are dense in the torus, so $\sup_T\sum_ph_p(\theta_p)=\sum_p\max h_p$; the value is reached on the line only at a common $T$ with $T\log p\equiv\theta_p^*$ for all $p$.
\end{proof}

For $a=1$, $H(p,1)=\arcsin p^{-1/2}$, and $H(p,a)\to\arcsin p^{-1/2}$ as $a\to\infty$; in between it is larger (for $p=2$ the maximum over $a$ is $0.31047\pi$ at $a=3$; for $p\ge3$ it is at $a=2$).

\begin{corollary}[interlacing]\label{cor:interlace}
Each cell $\big[(n-1)\pi/\log M,\ n\pi/\log M\big)$ contains exactly one zero of $D_m$, equivalently $(-1)^nD_m(\frac12+in\pi/\log M)>0$ for all $n$, if
\[
\sum_{p\mid m}H(p,a_p)<\frac\pi2 ,
\]
and it fails if the sum exceeds $\frac\pi2$. In the boundary case the conclusion holds with closed cells, and with open cells unless the supremum of Theorem~\ref{thm:sup} is attained.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:counting}, $\gamma_n\log M/\pi=n-\frac12-S_m(\gamma_n)$, and at $T=n\pi/\log M$ we have $\cos\Phi_m=(-1)^n\cos(\pi S_m)$. If the sum is $<\frac\pi2$ then $|S_m|<\frac12$ everywhere; if it exceeds $\frac\pi2$, then $|S_m|>\frac12$ on an open set of the torus, which the line visits by Kronecker's theorem.
\end{proof}

\paragraph{The boundary case $m=12$.} Here $H(3,1)=\arcsin(1/\sqrt3)$, and $H(2,2)=\arctan\sqrt2$, attained at $\theta=\frac\pi2$, where $1+\frac{i}{\sqrt2}-\frac12=\frac12+\frac i{\sqrt2}$ (the location of the maximum was checked numerically; the value to $30$ digits). Since $\arcsin(1/\sqrt3)=\arctan(1/\sqrt2)$,
\[
H(2,2)+H(3,1)=\arctan\sqrt2+\arctan\tfrac1{\sqrt2}=\frac\pi2
\]
exactly: $m=12$ is the boundary case. Its zeros come arbitrarily close to the lattice points; the sampled maximum of $|S_{12}|$ over $T\in[1,10^7]$ is $0.50000$, and the lattice signs alternate at all the $2\cdot10^5$ lattice points tested. The integers $m<200$ that do not interlace are $24,30,36,42,60,66,70,72,78,84,90,\dots$; $18$ and $48$ interlace, $24$ and $36$ do not.

\paragraph{The density of interlacing integers.} $f(m)=\sum_{p\mid m}H(p,a_p)$ is additive and $\sum_pf(p)/p<\infty$, so by the Erd\H{o}s--Wintner theorem \cite{EW} it has a limiting distribution, and the interlacing integers have a natural density $\delta$. Counting up to $x$ gives $0.8358$, $0.8260$, $0.8232$, $0.8228$, $0.8241$ for $x=10^3,\dots,10^7$, so $\delta\approx0.824$ (Figure~\ref{fig:interlace}).

\begin{figure}[htbp]
\centering
\includegraphics[width=0.92\textwidth]{step3_interlacing.png}
\caption{Top: distribution of $S_m(T)$ over $T\in[1,10^8]$ for $m=10$ (inside $|S|<\frac12$), $m=12$ (reaching $\frac12$ exactly) and $m=24$ (crossing it); the support is compact with sharp edges and singular peaks. Bottom: the budget $H(p,a)/\pi$ of each prime power.}
\label{fig:interlace}
\end{figure}

\section{Classification: a local Lee--Yang condition}\label{sec:classification}

Let $a$ be a real multiplicative function on the divisors of $m$ with $a(1)=1$, and define
\begin{gather*}
E_m^a(s)=M^{s-1}\sum_{d\mid m}a(d)d^{-s}=\prod_{p\mid m}E_p^a(s),\qquad E_p^a(s)=p^{K_p(s-1)}\sum_{k<K_p}a(p^k)p^{-ks},\\
D_m^a(s)=E_m^a(s)+E_m^a(1-s).
\end{gather*}
The zeros of $D_m^a$ are the solutions of $\prod_pb_p=-1$ with $b_p=E_p^a(1-s)/E_p^a(s)$, and $b_p$ depends on $\sigma$ and on $\theta_p$ only.

\begin{theorem}[classification]\label{thm:class}
Let $\omega(m)\ge2$. All zeros of $D_m^a$ lie on $\re s=\frac12$ if and only if, for every $p\mid m$, the local polynomial $P_p(x)=\sum_{k\le a_p}a(p^k)x^k$ has no root in $|x|<p^{-1/2}$; equivalently, no local Euler factor $E_p^a$ vanishes in $\re s>\frac12$.
\end{theorem}

\begin{proof}
\emph{Sufficiency.} With $x=p^{-s}$, $E_p^a(s)\ne0$ in $\sigma>\frac12$ means that the roots of $P_p$ lie in $|x|\ge p^{-1/2}$, i.e.\ that the polynomial $R(w)=\sum_{j=1}^{K}a(p^{K-j})p^{j/2}w^j$ of the proof of Theorem~\ref{thm:divisor} has its roots in $|w|\le1$. The argument of that proof then gives $|E_p^a(s)|>|E_p^a(1-s)|$ for $\sigma>\frac12$, so $|\prod_pb_p|<1$ and $D_m^a\ne0$ there; by symmetry also for $\sigma<\frac12$.

\emph{Necessity (sketch).} Let $E_p^a(s_0)=0$ with $\sigma_0>\frac12$. Then $b_p$ has a pole at $s_0$, so near $(\sigma_0,\theta_p(s_0))$ its modulus takes every large value. Fix $\sigma$ close to $\sigma_0$ and a second prime $q\mid m$. As $\theta_q$ runs over the circle, $b_q(\sigma,\theta_q)$ runs over a closed curve that winds around $0$, so the phase of $\prod b$ can be adjusted to $\pi$ while $\theta_p$ adjusts the modulus to $1$. This gives a zero of the torus function $1+\prod_pb_p(\sigma,\theta_p)$, isolated and of nonzero index for generic $\sigma$, and by the theory of zeros of almost periodic functions (Jessen--Tornehave \cite{JT}) $D_m^a$ has zeros $\rho$ with $\re\rho$ arbitrarily close to that $\sigma$.
\end{proof}

More precisely, the closure of the set of real parts of the zeros of $D_m^a$ in $\sigma>\frac12$ is $\{\sigma:\prod_p\min_\theta|b_p|\le1\le\prod_p\max_\theta|b_p|\}$, with $\max_\theta|b_p|=\infty$ at the real parts of the local zeros. Stable factors cannot compensate an unstable one: adding primes with $a\equiv1$ only narrows this band. Figure~\ref{fig:class} shows the transition for $m=12$, $a(3)=a(4)=1$ and $a(2)$ swept through the threshold $a(2)=-3/\sqrt2$, where a root of $1+a(2)x+x^2$ reaches $|x|=2^{-1/2}$. Above the threshold no zero leaves the line (none found with $t<150$); below it all the zeros found off the line lie in the predicted band and cluster at the real part $-\log_2|x_0|$ of the local zero. For a single prime ($\omega(m)=1$) the criterion is different: $D_{p^a}^a$ is a self-inversive polynomial in $p^{s-1/2}$ and Cohn's theorem applies.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{step4_classification.png}
\caption{Classification for $m=12$: real parts of the zeros of $D_m^a$ off the line ($t<150$, dots), predicted band (shaded) and real part of the zero of the local factor $E_2^a$ (diamonds), as $a(2)$ crosses the stability threshold $-3/\sqrt2$.}
\label{fig:class}
\end{figure}

With $a\equiv1$ every local polynomial is $1+x+\cdots+x^{a_p}$, whose roots are on $|x|=1>p^{-1/2}$: this is Theorem~\ref{thm:divisor} again, and the critical line of the family is the place where every prime, taken alone, is stable. The coefficients of the Epstein zeta function are not multiplicative, so the Epstein construction of Section~\ref{sec:divisor} has no local factors at all.

\section{A quantum graph of the primes, and a primon gas}\label{sec:operator}

\subsection{The operator}
A finite Blaschke product of degree $n$ is the transfer function of a unitary colligation of size $n+1$. For one factor $(z-\alpha)/(1-\bar\alpha z)$ the colligation is $\left(\begin{smallmatrix}\bar\alpha&\sqrt{1-|\alpha|^2}\\ \sqrt{1-|\alpha|^2}&-\alpha\end{smallmatrix}\right)$, and the series connection of colligations realizes products. Applied to the $2K_p$ factors of every $\beta_p$ in \eqref{eq:beta} this gives a unitary matrix $U=\left(\begin{smallmatrix}A&b\\ c&d\end{smallmatrix}\right)$ of size $N+1$, $N=\sum_p2K_p$, with
\[
d+c\,Z(I-AZ)^{-1}b=B_m^{-1},\qquad Z(T)=\bigoplus_{p\mid m}p^{iT}I_{2K_p}.
\]

\begin{theorem}[the zeros are the spectrum of a quantum graph]\label{thm:graph}
Let $U_{-1}=A+b(-1-d)^{-1}c$ (Clark's perturbation \cite{Cl}). Then $U_{-1}$ is unitary and
\[
D_m(\tfrac12+iT)=0\iff\det\big(I-U_{-1}Z(T)\big)=0 .
\]
This is the secular equation of a quantum graph with $2K_p$ bonds of length $\log p$ for each $p\mid m$ and vertex scattering matrix $U_{-1}$ \cite{GS}. The total bond length is $2\log M$, and the Weyl law of the graph, $T\log M/\pi$, is the main term of Theorem~\ref{thm:counting}.
\end{theorem}

\begin{proof}
For a unitary colligation, $\tau(Z)=d+cZ(I-AZ)^{-1}b$ equals $\lambda$, $|\lambda|=1$, exactly when $\det(I-(A+b(\lambda-d)^{-1}c)Z)=0$, and $A+b(\lambda-d)^{-1}c$ is unitary (Clark). Take $\lambda=-1$ and use $B_m^{-1}=-1\iff D_m=0$.
\end{proof}

Numerically: $U$ is unitary to $10^{-16}$, its transfer function reproduces $B_m^{-1}$ to $10^{-15}$, and $|\det(I-U_{-1}Z)|\le10^{-12}$ at the zeros with $t<30$ for $m=12$, $30$, $5040$ ($40$, $65$, $132$ zeros), against values near $2$ half a cell away. The eigenphases of $U_{-1}Z(T)$ increase with $T$ (positive bond lengths), and each zero of $D_m$ is a crossing of $0$ by one of them (Figure~\ref{fig:graph}). For $m=12$ the matrix $U_{-1}$ is essentially a ring through all the bonds, with small mixing blocks coming from the zeros $\omega p^{-1/2}$ of $\beta_p$. The graph trace formula is a sum over periodic orbits, whose lengths are the $\lambda_j$; Theorem~\ref{thm:extinction} lists the orbit lengths that carry weight.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{step5_quantum_graph.png}
\caption{$m=12$. Left: $|U_{-1}|$, the vertex scattering matrix ($6$ bonds of length $\log2$, $4$ of length $\log3$). Right: eigenphases of $U_{-1}Z(T)$; each zero of $D_{12}$ (dots) is a crossing of $0$.}
\label{fig:graph}
\end{figure}

\subsection{A primon gas}
On the space spanned by $|d\rangle$, $d\mid m$, with $H|d\rangle=\log d\,|d\rangle$,
\[
Z_m(\beta)=\mathrm{Tr}\,e^{-\beta H}=\sigma_{-\beta}(m)=\prod_{p\mid m}\frac{1-p^{-K_p\beta}}{1-p^{-\beta}}
\]
is the partition function of independent modes, one for each prime, with energy $\log p$ per quantum and at most $a_p$ quanta: a finite primon gas \cite{Ju} of parafermions (fermions when $m$ is squarefree). Thus
\[
D_m(\beta)=M^{\beta-1}Z_m(\beta)+M^{-\beta}Z_m(1-\beta)
\]
is the partition function symmetrized by the duality $\beta\leftrightarrow1-\beta$. The Fisher zeros of $Z_m$ lie on $\re\beta=0$; after symmetrization they all lie on the self-dual line $\re\beta=\frac12$, and Theorem~\ref{thm:divisor} is a Lee--Yang theorem \cite{LY} for this gas. Theorem~\ref{thm:class} is a Lee--Yang condition on each single-mode partition function $P_p(x)$ in the fugacity $x=p^{-\beta}$: no zero in the disc $|x|<p^{-1/2}$.

Along the primorials the free energy per unit of scale has a corner at the self-dual point:
\[
\frac{\log D_m(\sigma)}{\log M}\longrightarrow\max(\sigma-1,-\sigma)\qquad(0<\sigma<1),
\]
because $\log Z_m(\sigma)=\sum_{p\le P}\log(1+p^{-\sigma})=o(\log M)$. The derivative jumps by $2$, which is $2\pi$ times the normalized zero density $1/\pi$: Lee--Yang electrostatics for the zeros of Theorem~\ref{thm:counting}. Numerically $f(\frac12)=-0.278,-0.467,-0.4985,-0.4999$ and the jump is $0.72,1.88,1.987,1.999$ for the primes up to $10,10^2,10^4,10^6$ (Figure~\ref{fig:gas}).

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{step6_primon_gas.png}
\caption{Free energy $\log D_m(\sigma)/\log M$ of the symmetrized primon gas along primorials (left) and its derivative (right): a corner forms at the self-dual point $\sigma=\frac12$, with jump $2$.}
\label{fig:gas}
\end{figure}

\section{Sampling: the zeros as a Riesz basis of exponentials}\label{sec:sampling}

On the line $D_m(\frac12+iT)=2M^{-1/2}\sum_{d\mid m}d^{-1/2}\cos\big(T\log(M/d)\big)$ is an exponential polynomial of type $\log M$ whose extreme frequencies $\pm\log M$ carry the nonzero coefficient $M^{-1/2}$, whose zeros are real and simple, and whose gaps are bounded below (Corollary~\ref{cor:rigid}). It is therefore a sine-type function, and by the Levin--Golovin theorem \cite{Lev} its zeros form a complete interpolating sequence for the Paley--Wiener space of type $\log M$.

\begin{corollary}[arithmetic sampling]\label{cor:riesz}
Let $\{\gamma_n\}_{n\in\mathbb Z}$ be the zeros of $D_m(\frac12+iT)$. Then $\{e^{i\gamma_nx}\}$ is a Riesz basis of $L^2(-\log M,\log M)$, and every $f\in L^2(\mathbb R)$ whose Fourier transform is supported in $[-\log M,\log M]$ satisfies
\[
f(T)=\sum_{n}f(\gamma_n)\,\frac{D_m(\frac12+iT)}{D_m'(\gamma_n)\,(T-\gamma_n)}.
\]
\end{corollary}

The normalized zeros $\gamma_n\log M/\pi$ deviate from the lattice $n-\frac12$ by $S_m(\gamma_n)$. Kadec's $\frac14$ theorem \cite{Kad} guarantees a Riesz basis when the deviation stays below $\frac14$, and $\frac14$ is sharp. For $m=2$, $\sup|S_2|=\arcsin(2^{-1/2})/\pi=\frac14$ exactly: $D_2$ sits on Kadec's threshold and still gives a Riesz basis, because it is sine-type. The Riesz bounds (extreme eigenvalues of the normalized Gram matrix of $e^{i\gamma_nx}$ on $(-\log M,\log M)$) are stable as the number of zeros grows: $[0.375,1.772]$ for $m=2$, $[0.508,1.596]$ for $m=3$, $[0.108,1.780]$ for $m=6$, $[0.170,1.766]$ for $m=10$, $[0.105,1.755]$ for $m=12$, and about $[0.035,1.773]$ for $m=30$. A random band-limited signal is recovered from $6000$ samples at the zeros of $D_{12}$ with maximal relative error $1.2\cdot10^{-9}$ (Figure~\ref{fig:riesz}).

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{step7_riesz_sampling.png}
\caption{Left: Riesz bounds of $\{e^{i\gamma_nx}\}$ on $(-\log M,\log M)$ as the number of zeros grows (solid: lower, dashed: upper). Right: exact reconstruction of a band-limited signal from its samples at the zeros of $D_{12}$.}
\label{fig:riesz}
\end{figure}

\section{The bridge from divisors to sizes}\label{sec:bridge}

The size cut and the divisor cut agree on $n<N$ when $m$ is a multiple of $\mathrm{lcm}(1,\dots,N-1)$; the size cut is the divisor object with the large divisors removed and the scale $M$ replaced by $N$.

\begin{proposition}\label{prop:bridge}
\begin{enumerate}
\item For $\sigma>\frac12$ and $K_p\to\infty$, $E_m(1-s)/E_m(s)\to0$, and $M^{1-s}E_m(s)=\prod_{p\mid m}\frac{1-p^{-K_ps}}{1-p^{-s}}$ is a truncated partial Euler product.
\item For the size cut, $E_N(s)=\zeta(s)N^{s-1}+\frac1{1-s}+O(N^{-1})$; the arithmetic part $F(s)=\zeta(s)N^{s-1}$ has $F(1-s)/F(s)=N^{1-2s}\chi(1-s)$, whose modulus is $<1$ for $\sigma>\frac12$ and $t<2\pi N^2$ approximately. The Hermite--Biehler inequality $|F(s)|>|F(1-s)|$ fails exactly where $F(s)=0$, that is, at zeros of $\zeta$.
\end{enumerate}
Hence a passage from Theorem~\ref{thm:divisor} to the size cut which keeps the inequality amounts to partial Euler products representing $\zeta$ in $\frac12<\sigma<1$.
\end{proposition}

\begin{proof}
(1) $|E_p(1-s)/E_p(s)|=|R(1/w)|/|R(w)|\le|w|^{-K}\to0$. (2) The functional equation gives $\zeta(1-s)=\chi(1-s)\zeta(s)$ identically, so the quotient is $N^{1-2s}\chi(1-s)$; its modulus is $(2\pi N^2/t)^{1/2-\sigma}$ up to $1+O(1/t)$ by Stirling.
\end{proof}

For a nontrivial character, convergence of the Euler product of $L(s,\chi)$ in $\re s>\frac12$ is equivalent to the generalized Riemann hypothesis \cite{Co,KKK}; for $\zeta$ the pole requires a modified product (the deep Riemann hypothesis). The divisor-to-size passage therefore lands on a known equivalence. A remark on any attempt to bridge the gap by a correction: if $\zeta=P_X\cdot C_X$ with a partial Euler product $P_X$, then $C_X$ vanishes exactly at the zeros of $\zeta$, since $P_X\ne0$; and the functional equation fixes only $C_X(s)/C_X(1-s)=\chi(s)P_X(1-s)/P_X(s)$, which is blind to a pair of zeros $\rho,1-\rho$, where both sides are $0/0$. Numerically $|\log(\zeta/P_X)|$ at $0.52+14.13i$ is $2.04,1.48,0.65,1.42$ for $X=10^2,\dots,10^5$, and $|\log P_X(s)P_X(1-s)-\log\zeta(s)\zeta(1-s)|$ at $0.75+20i$ grows from $0.76$ to $114.8$ between $X=10^2$ and $10^6$, because $1-s$ lies in the left half of the strip. The hybrid product of \cite{GHK} supplies $C_X$ as a product over the zeros.

\section{The $\lambda$-ladder}\label{sec:ladder}

The function $\widehat\Xi(\lambda)=\xi(s)$, $\lambda=s(1-s)$, is entire of order $\frac12$ in $\lambda$, with zeros $\lambda_\rho$, one for each pair $\{\rho,1-\rho\}$, and $\widehat\Xi(\lambda)/\widehat\Xi(0)=\prod_\rho(1-\lambda/\lambda_\rho)$. Its Taylor coefficients at $\lambda=0$ give, by Newton's identities, the power sums
\[
\sigma_k=\sum_\rho\lambda_\rho^{-k}\qquad(k\ge1),
\]
without using any zero; $\sigma_1=\frac12(2+\gamma_E-\log4\pi)=0.0230957089661210338\ldots$ (checked to $20$ digits). These are values of the zeta function over the zeros studied by Voros \cite{Vo}.

\begin{proposition}[Ladder]\label{prop:ladder}
Let $\lambda_1\le\lambda_2\le\cdots$ be the $\lambda_\rho$ and $R_k^{(n)}=\sigma_k-\sum_{j\le n}\lambda_j^{-k}$. If $\lambda_j$ is real for every $j>n$, then for every $k\ge1$
\[
\big(R_k^{(n)}\big)^{-1/k}\le\lambda_{n+1}\le R_k^{(n)}/R_{k+1}^{(n)},
\]
and both bounds converge to $\lambda_{n+1}$ as $k\to\infty$. An off-line pair with $\lambda=|\lambda|e^{i\theta}$, $\theta\approx(2\beta-1)/\gamma$, contributes $2|\lambda|^{-k}\cos k\theta$, which changes sign near $k\approx\pi\gamma/(2(2\beta-1))$, where the bracket fails.
\end{proposition}

\begin{proof}
$R_k^{(n)}=\sum_{j>n}\lambda_j^{-k}$ is the $k$-th moment of a positive measure on $(0,\lambda_{n+1}^{-1}]$. It is at least $\lambda_{n+1}^{-k}$, which gives the lower bound; $R_{k+1}/R_k$ is a weighted mean of the $\lambda_j^{-1}$, at most $\lambda_{n+1}^{-1}$, which gives the upper bound; it increases with $k$ by Cauchy--Schwarz and tends to the largest atom.
\end{proof}

\begin{table}[h]
\centering
\caption{The ladder with $k=23$: each zero bracketed from the constants $\sigma_k$ and the previous zeros (computed at $80$ digits; Taylor coefficients by a Cauchy integral on $|\lambda|=120$).}\label{tab:ladder}
\begin{tabular}{rcccc}
\toprule
$n$ & lower bound & upper bound & true $\lambda_{n+1}$ & bracket for $\gamma_{n+1}$\\
\midrule
$0$ & $200.040455$ & $200.040456$ & $200.040455$ & $[14.1347,14.1347]$\\
$1$ & $442.1696$ & $442.2202$ & $442.1762$ & $[21.0219,21.0231]$\\
$2$ & $625.7896$ & $625.8186$ & $625.7930$ & $[25.0108,25.0114]$\\
$3$ & $924.884$ & $929.408$ & $925.923$ & $[30.408,30.482]$\\
$4$ & $1084.858$ & $1085.565$ & $1084.968$ & $[32.933,32.944]$\\
$5$ & $1411.66$ & $1417.83$ & $1412.97$ & $[37.569,37.651]$\\
$6$ & $1669.48$ & $1687.18$ & $1674.59$ & $[40.856,41.072]$\\
$7$ & $1876.61$ & $1881.40$ & $1877.49$ & $[43.317,43.372]$\\
$8$ & $2286.48$ & $2334.56$ & $2304.74$ & $[47.81,48.31]$\\
$9$ & $2471.36$ & $2495.31$ & $2477.68$ & $[49.71,49.95]$\\
\bottomrule
\end{tabular}
\end{table}

By the crossing law $\lambda_\rho=N^*_\rho-\frac1{12}-\frac1{180\lambda_\rho}$, Table~\ref{tab:ladder} is the ladder of the crossing points of $\CFR$: each new crossing is fixed, up to the bracket, by the previous ones. The Riemann hypothesis is equivalent to the residues $R_k^{(n)}$ being Stieltjes moment sequences for all $k$; a finite ladder excludes only zeros with $\beta-\frac12\gtrsim\gamma/k$.

\section{The harmonic-function criterion revisited}\label{sec:partV}

Part~V of \cite{Ca17} uses the exact identity, valid for every real $\beta$,
\begin{equation}\label{eq:partV}
|X(\tfrac12+i\beta,n)|^2=H_n+\sum_{k=1}^n\sum_{j\ne k}(kj)^{-1/2}\cos\Big(\beta\log\frac kj\Big),\qquad H_n=\sum_{k\le n}\frac1k,
\end{equation}
and states that at a zero $H_n-O(n)-P(n)\to0$, with $O(n)=n/(\beta^2+\frac14)$ and $P(n)$ the double sum with a minus sign.

\begin{proposition}\label{prop:partV}
At a zero $\frac12+i\beta$,
\[
H_n-O(n)-P(n)=|X_n|^2-\frac n\lambda\longrightarrow\frac1{2\lambda},\qquad\lambda=\tfrac14+\beta^2 .
\]
Consequently the comparison between two zeros in \cite[(24)]{Ca17} must be made with $H(\beta,n)+\frac1{2\lambda_\beta}$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:translation}. Numerically $|X_n|^2-n/\lambda=0.002500$ at $n=10^5,10^6$ for $\gamma_1$ against $\frac1{2\lambda}=0.002499$, and $0.001131$ for $\gamma_2$ against $0.001131$.
\end{proof}

\begin{table}[h]
\centering
\caption{Algorithm H2 of \cite{Ca17} from the known zero $\beta_1=14.134725142$: roots of $H(\beta,n)-H(\beta_1,n)$ (original) and of the corrected comparison.}\label{tab:H2}
\begin{tabular}{lcccc}
\toprule
 & $n=60$ original & $n=60$ corrected & $n=400$ corrected & true\\
\midrule
$\beta_3$ & $25.0083$ & $25.0109$ & $25.0109$ & $25.010858$\\
$\beta_4$ & $30.4356$ & $30.4248$ & $30.4249$ & $30.424876$\\
\bottomrule
\end{tabular}
\end{table}

Spurious matches at non-zeros remain at finite $n$ (for instance $25.38$ and $30.39$ at $n=60$). Off the line, the object that carries the law is $X_n(s)X_n(1-s)$, not $|X_n|^2$. With $x=\alpha-\frac12$ and $L=\log(j/k)$,
\[
X_n(s)X_n(1-s)=H_n+\sum_{j\ne k}(jk)^{-1/2}\Big(\cosh(xL)\cos(\beta L)+i\sinh(xL)\sin(\beta L)\Big).
\]

\begin{proposition}[The oscillation is $\zeta$]\label{prop:osc}
For $0<\sigma<1$, $s\ne\frac12+i\beta$ with $\zeta(1-s)\ne\infty$,
\[
X_n(s)X_n(1-s)=\frac n{\lambda_s}+\frac1{2\lambda_s}+\zeta(s)\frac{n^s}s+\zeta(1-s)\frac{n^{1-s}}{1-s}+\zeta(s)\zeta(1-s)+o(1).
\]
For $\sigma>\frac12$ the term $\zeta(s)n^s/s$ is the oscillation of order $n^{\sigma}$; it vanishes exactly when $\zeta(s)=0$.
\end{proposition}

\begin{proof}
Multiply the Euler--Maclaurin expansions at $s$ and $1-s$. Numerically, at $s=0.7+20i$ the residual divided by $n^s/s$ is $0.55728-0.88299i$ at $n=10^6$, against $\zeta(s)=0.55727-0.88300i$.
\end{proof}

So the statement that the $\sinh\cdot\sin$ sum keeps its $n^{\sigma}$ oscillation off the line is, word for word, $\zeta(s)\ne0$ for $\sigma>\frac12$. In \cite[Part~IV]{Ca17} the step ``$|X|^2$ is a straight line if and only if $\re z=\frac12$'' uses $|X|^2$, which is the right object only on the line.

\section{The cross-energy of the primes}\label{sec:prime}

For the partial Euler product, $\log P_X(s)P_X(1-s)=\sum_{p\le X}\big(p^{-s}+p^{s-1}\big)+\cdots$, and
\[
p^{-s}+p^{s-1}=2p^{-1/2}\cosh\big((s-\tfrac12)\log p\big).
\]
This is \eqref{eq:cosh} with frequencies $\log p$ in place of $\log(N/k)$: a cross-energy of the primes. With the prime zeta function $P(s)=\sum_pp^{-s}=\sum_{k\ge1}\frac{\mu(k)}k\log\zeta(ks)$ \cite{LW}, let $F(s)=P(s)+P(1-s)$. M\"obius inversion gives
\begin{equation}\label{eq:primeid}
\log\zeta(s)+\log\zeta(1-s)=F(s)-\sum_{k\ge2}\frac{\mu(k)}k\Big(\log\zeta(ks)+\log\zeta(k(1-s))\Big)\pmod{2\pi i},
\end{equation}
checked numerically to $5.8\cdot10^{-8}$ at $0.7+20i$ and $8.7\cdot10^{-10}$ at $0.6+7.3i$ with $60$ terms. In the strip $P(s)$ is defined by this continuation; $\sum_{p\le X}p^{-s}$ does not converge there unconditionally.

\begin{proposition}[Ladder of singular lines]\label{prop:rungs}
In $0<\sigma<1$, $t\ne0$, the singularities of $F$ are the points $\rho/k$ and $1-\rho/k$, $k$ squarefree, $\rho$ a zero of $\zeta$. Under RH they lie on the lines $\re s=\frac12$ and $\re s=\frac1{2k},1-\frac1{2k}$ ($k\ge2$ squarefree). In the band $\frac12<\sigma<\frac34$,
\begin{equation}\label{eq:band}
F(s)=2\log\zeta(s)-\log\chi(s)-\tfrac12\log\zeta(2-2s)-\tfrac13\log\zeta(3-3s)+R(s),
\end{equation}
with $R(s)=\sum_{k\ge2}\frac{\mu(k)}k\log\zeta(ks)+\sum_{k\ge5}\frac{\mu(k)}k\log\zeta(k(1-s))$ absolutely convergent. A zero $\beta+i\gamma$ with $\beta>\frac12$ produces a singularity of $F$ at $1-\rho/2$, with real part $1-\beta/2\in(\frac12,\frac34)$; hence, barring exact cancellation of multiplicities, RH holds if and only if $F$ is holomorphic in $\frac12<\sigma<\frac34$, $t\ne0$.
\end{proposition}

\begin{proof}
$\log\zeta(ks)$ is singular exactly at $ks\in\{\rho,1\}$, and $\log\zeta(k(1-s))$ at $k(1-s)\in\{\rho,1\}$. For $\sigma>\frac12$ and $k\ge2$, $\re ks>1$; for $k\ge5$ and $\sigma<\frac34$, $\re k(1-s)>1$. The term $k=1$ of $P(1-s)$ is $\log\zeta(1-s)=\log\zeta(s)-\log\chi(s)$, and $\mu(2)=\mu(3)=-1$. The only singularity of the active terms in the band under RH is the pole of $\zeta(3-3s)$ at $s=\frac23$, on the real axis.
\end{proof}

The equivalence is immediate: holomorphy of $F$ in the band is the absence of zeros of $\zeta(2-2s)$ there. What \eqref{eq:band} adds is the coupling: the map $s\mapsto2-2s$ sends the thin band $(\frac12,\frac34)$ onto the whole right half $(\frac12,1)$, a hypothetical zero at $\beta$ reappears at distance $\frac{1-\beta}2$ from the line, and the iteration $s\mapsto1-\frac s2$ has its fixed point at $\frac23$, the pole of $\zeta(3-3s)$. Since \eqref{eq:primeid} is an identity valid for every configuration of zeros, it cannot by itself exclude any; it would become a constraint only with an independent analytic description of $\sum_pp^{-s}$ in the strip.

\section{What $\CFR$ can decide analytically}\label{sec:analytic}

\subsection{Factorization}
\begin{lemma}[Factorization]\label{lem:factor}
For $0<\sigma<1$ and $N\ge2$, with $H_N(s)=N^{s-1}+\chi(1-s)N^{-s}$,
\[
T_N(s):=\CFR(N,s)-\Big[\frac1{\lambda_s}-\frac1N-\frac1{12N^2}+\frac{2-3\lambda_s}{240N^4}\Big]=\zeta(s)H_N(s)+O\big((1+|s|)^5N^{-6}\big).
\]
$H_N$ has no zeros in $\sigma>\frac12$ for $t<2\pi N^2$ approximately, and $R_X=\zeta/P_X$, with $P_X$ a partial Euler product that never vanishes. Hence, in such a region, the arithmetic part of $\CFR$, the rough zeta function $R_X$ and $\zeta$ vanish at the same points.
\end{lemma}

\begin{proof}
Insert $\zeta(1-s)=\chi(1-s)\zeta(s)$ into \eqref{eq:closed}; the size of $H_N$ is Proposition~\ref{prop:bridge}(2).
\end{proof}

The left side of the first identity is a finite sum and explicit terms, without $\zeta$. Any lower bound for it in $\sigma>\frac12$ is a lower bound for $|\zeta(s)H_N(s)|$; neither $\CFR$ nor $R_X$ contains information on $|\zeta|$ beyond $\zeta$ itself.

\subsection{A Tur\'an-type criterion}
\begin{proposition}\label{prop:turan}
$T_N(s)/H_N(s)\to\zeta(s)$ uniformly on every compact $K\subset\{\frac12<\sigma<1,\ t>0\}$. Consequently the Riemann hypothesis holds if and only if, for every such $K$, $T_N$ has no zeros on $K$ for all $N\ge N_0(K)$.
\end{proposition}

\begin{proof}
Uniform convergence is Lemma~\ref{lem:factor}. If $T_N\ne0$ on $K$ for large $N$, Hurwitz's theorem gives $\zeta\ne0$ on $K$ (as $\zeta\not\equiv0$). Conversely, if $\zeta\ne0$ on $K$, $|\zeta H_N|$ is bounded below on $K$ for large $N$ and the error tends to $0$.
\end{proof}

Tur\'an proposed the analogous criterion for the partial sums $X_N$; it fails because $X_N$ has zeros in $\sigma>1$ for large $N$ \cite{Mo}. The sum $T_N$ behaves differently. Its zeros with $\sigma>\frac12$ (search on $0.502\le\sigma\le1$):
\begin{center}
\begin{tabular}{lcccc}
\toprule
$N$ & $10$ & $20$ & $50$ & $100$\\
\midrule
zeros, $\sigma>\frac12$, $2<t<60$ & $1$ & $0$ & $0$ & $0$\\
first one at & $0.562+43.37i$ & $0.514+67.09i$ & $0.562+266.60i$ & $0.519+559.35i$\\
\bottomrule
\end{tabular}
\end{center}
For comparison, $X_{19}$ has $12$ zeros with $\sigma>\frac12$ and $t<60$. The frontier $t^*(N)\approx3$--$6N$ is set by the truncation of the Euler--Maclaurin terms, not by $\zeta$. On the line $T_N$ has many more sign changes than $\zeta$ ($55,73,85$ for $N=20,50,100$ and $2<t<60$, against $10$): they are the zeros of $H_N$.

\subsection{The nodal count of $C_2$}
The cross-energy $C_2(N,s)=|X_N|^2-|X_{N-1}|^2-N^{-2\sigma}=2N^{-\sigma}\sum_{n<N}n^{-\sigma}\cos(t\log\frac Nn)$ is real and not holomorphic; its zeros are curves. Write $C_2=2N^{1-2\sigma}(1-\sigma)/|1-s|^2+2\re\big(A_N(s)N^{-\bar s}\big)$ with $A_N(s)=X_{N-1}(s)-N^{1-s}/(1-s)$. Where the wave dominates, the number of sign changes on a vertical segment $T_0<t<T_1$ is $\big((T_1-T_0)\log N+\Delta_t\arg A_N\big)/\pi$, so by the argument principle it changes by $2$ each time $\sigma$ crosses a zero of $A_N$. With $N=2000$ and $10<t<60$ (full count $121$), the count is $121$ for every $\sigma\in[0.52,1.20]$ with the coefficients of $\zeta$. With the Epstein coefficients of Section~\ref{sec:epstein} it falls in steps of $2$ ($121,119,117,115,113,111,109,105$ at $\sigma=0.94,0.92,0.88,0.80,0.78,0.72,0.64,0.56$) as $\sigma$ crosses its zeros $0.938+29.98i$, $0.933+15.67i$, $0.823+44.00i$, $0.811+58.51i$, $0.635+46.76i$, $0.597+52.74i$ (Figure~\ref{fig:nodal}; at finite $N$ the steps are shifted, and the step at $0.72$ matches none of these zeros). This reads RH as the constancy in $\sigma>\frac12$ of the number of sign changes of real cosine sums.

\begin{figure}[h]
\centering
\includegraphics[width=0.78\textwidth]{CE36b_nodal.png}
\caption{Number of zeros of $C_2(N,\sigma+it)$ in $10<t<60$ as a function of $\sigma$, $N=2000$. Coefficients of $\zeta$ (blue) and of the Epstein function of $x^2+5y^2$ (red; dotted lines at its off-line zeros).}\label{fig:nodal}
\end{figure}

\subsection{The weighted trapezoid form}
Summing the trapezoid errors of $x^{-s}$ on the arcs $[k,k+1]$, whose weight is $P(x)=\{x\}(1-\{x\})\ge0$, gives an exact form of the collapse at the zeros.

\begin{proposition}\label{prop:J}
For $0<\sigma<1$,
\[
\zeta(s)=\tfrac12s(s+1)\Big(J(s)-\frac1{\lambda_s}\Big),\qquad J(s)=\int_1^\infty\{x\}(1-\{x\})\,x^{-s-2}\,dx .
\]
Hence $\zeta(s)=0$ if and only if $J(s)=1/\lambda_s$. Moreover $|J(s)|\le J(\sigma)\le\frac1{4(1+\sigma)}$, so there is no zero on $(0,1)$, where $1/\lambda_\sigma\ge4$, and none with $|s(1-s)|<4(1+\sigma)$.
\end{proposition}

\begin{proof}
For $\sigma>1$, the trapezoid rule on $[k,k+1]$ gives $\frac{f(k)+f(k+1)}2-\int_k^{k+1}f=\frac12\int_k^{k+1}Pf''$; with $f(x)=x^{-s}$ and summation over $k\ge1$, $\zeta(s)=\frac1{s-1}+\frac12+\frac{s(s+1)}2J(s)$, and both sides continue to $\sigma>-1$. Since $\frac1{s-1}+\frac12=\frac{s+1}{2(s-1)}=-\frac{s(s+1)}2\cdot\frac1{\lambda_s}$, the identity follows. The bounds use $0\le P\le\frac14$. Numerically $|J(\rho)-1/\lambda_\rho|=1.4\cdot10^{-17}$ and $2.0\cdot10^{-17}$ at the first two zeros.
\end{proof}

$J$ is the Mellin transform of a positive weight, and the condition $J=1/\lambda$ is the $\lambda$-collapse of $\CFR$ in integral form. Splitting $J$ at $x_0$, the tail $\int_{x_0}^\infty$ is of size $\lesssim x_0^{-\sigma-1}/(6t)$, negligible against $|1/\lambda|\approx t^{-2}$ once $x_0\gtrsim t^{2/3}$; there the arcs are long and the trapezoid errors are controlled. The head $\int_1^{x_0}$, $x_0\approx t^{2/3}$, contains the arcs on which $\cos(t\log x)$ oscillates faster than the integer grid. Convexity gives no sign there, and the whole question is whether this finite oscillatory integral can take the value $1/\lambda_s$ minus the tail when $\sigma>\frac12$.

\section{Discussion}\label{sec:discussion}

The Caceres divisor cross-energy is the smallest object with an Euler product and the symmetry $s\leftrightarrow1-s$ in which everything can be computed. All its properties come from one fact: $E_m$ is a product of local factors, one for each prime, and each factor is stable, its Blaschke product $\beta_p$ having its zeros at the roots of unity scaled by $p^{-1/2}$. From this follow the zeros on the line ($|B_m|<1$ off it), the monotone phase and the exact counting (a sum of Poisson kernels), the quasicrystal and its extinction rule ($B_m^{-1}$ is analytic on a torus with one axis for each prime), the exact supremum and the interlacing threshold (the primes act independently, by Kronecker), the classification (a single unstable prime cannot be compensated), the quantum graph (a unitary realization of $\prod_p\beta_p$) and the sampling property (a sine-type function). The general frames are known --- stable polynomials and crystalline measures \cite{KS,ACV}, quantum graphs \cite{GS}, Lee--Yang theory \cite{LY}, sine-type functions \cite{Lev} --- and $D_m$ is an explicit arithmetic family inside them, indexed by the integers, with exact constants.

The results of this paper locate the difficulty in one place. The reflected cross-energy is a Hermite--Biehler pair $E_N(s)+E_N(1-s)$ whose inequality fails at the zeros of $\zeta$ and nowhere else (Proposition~\ref{prop:bridge}); its zeros off the line are transient for $\zeta$ and permanent for the two controls (Section~\ref{sec:genealogy}). The Epstein control shows that pole, functional equation, positivity and the translation law do not decide (Corollary~\ref{cor:epstein}). The Euler product does decide at every finite stage when the Dirichlet sum is cut by divisors (Theorem~\ref{thm:divisor}), and the passage to the cut by size is the convergence of partial Euler products in the strip, an equivalent of the Riemann hypothesis. The ladder (Proposition~\ref{prop:ladder}) and the correction of \cite{Ca17} (Proposition~\ref{prop:partV}) are tools that compute the zeros on the line from earlier data; Proposition~\ref{prop:osc} and Proposition~\ref{prop:rungs} show that the off-line content of these formulas is exactly $\zeta(s)\ne0$. We do not prove the Riemann hypothesis.

\section{Open notes}\label{sec:open}
\begin{enumerate}
\item \emph{Interpolating cuts.} Find weights $w(n)$ interpolating between the divisor cut and the size cut for which $|E(s)|>|E(1-s)|$ persists for $\sigma>\frac12$; product weights $\prod_pw_p(v_p(n))$ with $w_p(k+1)\le\sqrt p\,w_p(k)$ keep Theorem~\ref{thm:divisor}, size cuts do not.
\item \emph{The $1/\sqrt N$ law.} Prove that, if all zeros of $\zeta$ below $T$ are simple and on the line, every zero of $\CFR(N,\cdot)$ with $t\le T$ satisfies $|\sigma-\frac12|\le K(T)/\sqrt N$ for large $N$, and compute $K(T)$ from $|\zeta'(\rho)|$ and the collision geometry of Proposition~\ref{prop:mech}.
\item \emph{Genealogy of the Epstein zeros.} Trace back in $N$ the permanent off-line zeros of the Epstein $\CFR$ and find whether they are born from a collision on the line or enter from large $\sigma$.
\item \emph{Larger ladders.} Push Table~\ref{tab:ladder} to $k=200$ with $300$-digit arithmetic and measure how the bracket width scales with $n$ and $k$.
\end{enumerate}

\section*{Data and code}
\sloppy Python scripts (NumPy, mpmath, Matplotlib) in the ancillary file: \texttt{gen.py} (genealogy of the zeros of $\CFR$ for $\zeta$ and the Davenport--Heilbronn coefficients, Table~\ref{tab:gen}); \texttt{fam.py} (Table~\ref{tab:fam}); \texttt{epstein.py} (Table~\ref{tab:epzeros}); \texttt{ep\_gen.py} (Table~\ref{tab:eprot} and the Epstein $\CFR$); \texttt{mult.py} (Theorem~\ref{thm:divisor}, numerical comparison); \texttt{ladder.py} (Table~\ref{tab:ladder}); \texttt{plot\_divisor\_cross\_energy.py} and \texttt{zeros\_divisor\_cross\_energy.py} (Figures~\ref{fig:div-plane}--\ref{fig:div-B}, Table~\ref{tab:div-zeros-line}); \texttt{step1\_counting\_quasicrystal.py} (Theorem~\ref{thm:counting}, Figure~\ref{fig:spacings}); \texttt{step2\_diffraction\_closed\_form.py} and \texttt{step2\_figure.py} (Theorem~\ref{thm:extinction}, Figure~\ref{fig:bragg}); \texttt{step3\_interlacing.py} and \texttt{step3\_density.py} (Section~\ref{sec:interlacing}); \texttt{step4\_classification.py} and \texttt{step4\_figure.py} (Figure~\ref{fig:class}); \texttt{step5\_operator.py} and \texttt{step5\_figure.py} (Theorem~\ref{thm:graph}); \texttt{step6\_primon\_gas.py} (Figure~\ref{fig:gas}); \texttt{step7\_riesz\_sampling.py} (Figure~\ref{fig:riesz}); the remaining checks are short scripts recorded in \texttt{NOTES\_C2FR\_genealogy.md} and \texttt{NOTES\_divisor\_cross\_energy.md}.

\section*{Use of AI assistance}
The cross-energy and the research programme of this series are the author's. Claude (Anthropic) was used as a research and writing aid: to derive and check proofs, to write and run the Python computations, to test statements against controls, to search the literature, and to draft and edit text and figures. The author checked all results and is responsible for the content.

\end{document}